\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1.04in,headheight=14pt,headsep=24.9bp,footskip=25pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{palatino}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,booktabs}
\usepackage{graphicx,xcolor,tikz}
\usetikzlibrary{arrows.meta,calc,decorations.markings,positioning,patterns,backgrounds}
\usepackage{fancyhdr}
\usepackage[numbers,sort]{natbib}

\definecolor{ink}{HTML}{484C52}
\definecolor{warm}{HTML}{EC283C}
\definecolor{cool}{HTML}{1268EF}
\definecolor{accentarc}{HTML}{008365}
\definecolor{reversearc}{HTML}{AC680C}
\definecolor{boxline}{HTML}{736F69}

\title{Approximation Schemes for the\\
Euclidean Bipartite TSP\\[8pt]}

\author{%
  Sujoy Bhore\thanks{Department of Computer Science and
    Engineering, IIT Bombay, India.}\qquad
  Joseph S.B. Mitchell\thanks{Department of Applied Mathematics
    and Statistics, Stony Brook University, USA.}\qquad
  Csaba D. T\'oth\thanks{Department of Mathematics,
    California State University Northridge, Los Angeles, CA, USA}
}
\date{}

\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{empty}%
  \begingroup
    \centering
    {\LARGE\bfseries\@title\par}
    \vspace{11pt}
    {\large\@author\par}
  \endgroup
  \@thanks
  \setcounter{footnote}{0}%
}
\makeatother

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  bookmarksnumbered=true,bookmarksopen=false,pdfencoding=auto,
  pdftitle={Approximation Schemes for the Euclidean Bipartite TSP},
  pdfauthor={Sujoy Bhore, Joseph S.B. Mitchell, Csaba D. Tóth}]{hyperref}
\usepackage{bookmark}
\usepackage[figure]{hypcap} 
\setlist[enumerate]{leftmargin=*,topsep=4pt,itemsep=3pt,parsep=1pt}
\setlist[itemize]{leftmargin=*,topsep=4pt,itemsep=3pt,parsep=1pt}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand*\l@section[2]{\begingroup\def\@dotsep{1000}
  \@dottedtocline{1}{0pt}{2.35em}{#1}{#2}\endgroup}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\opt}{\mathrm{OPT}}
\newcommand{\ALT}{\mathrm{ALT}}
\newcommand{\TSP}{\mathrm{TSP}}
\newcommand{\dv}{\operatorname{div}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\W}[1]{\left\|#1\right\|_{\mathrm{tr}}}
\newcommand{\Wp}[1]{\left\|#1\right\|_{\mathrm{tr},p}}
\newcommand{\eps}{\varepsilon}

\newcommand{\dd}{\,d}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\length}{\operatorname{len}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\one}{\mathbf{1}}

\newcommand{\A}{\mathcal A}
\newcommand{\Q}{\mathcal Q}
\newcommand{\Lset}{\mathcal L}

\newcommand{\norm}[1]{\left\|#1\right\|}

\tikzset{
  pointmark/.style={circle,inner sep=0pt,minimum size=7.2pt,
                    outer sep=.2pt,draw=none},
  redsite/.style={pointmark,fill=warm},
  bluesite/.style={pointmark,fill=cool}
}

\newcommand{\poly}{\operatorname{poly}}
\newcommand{\Mrb}{M_{\mathrm{rb}}}
\newcommand{\topic}[1]{\par\addvspace{7pt}\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\arxivref}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\newcommand{\doiref}[1]{\mbox{\href{https://doi.org/#1}{doi:#1}}}

\renewenvironment{abstract}{\par\addvspace{12pt}\centerline{\bfseries Abstract}
  \medskip\noindent\ignorespaces}{\par}

\begin{document}
\maketitle

\begin{abstract}
Given a set of $n$ points in Euclidean space, with equally many red and blue points, we seek a shortest tour that visits the points alternately by color. We give a deterministic polynomial-time approximation scheme (PTAS) in the plane and in three dimensions, answering a question of Baltz (2001).
In the plane, we compute a $(1+\eps)$-approximation in time $(1/\eps)^{O(1/\eps^2)}\poly(n)$, giving an efficient PTAS (EPTAS).
In three dimensions, the running time is $n^{O((1/\eps^2)\log(1/\eps))}$.
In higher fixed dimensions, we obtain a quasipolynomial-time approximation scheme.

In the plane, a line separating the colors crosses every edge of every alternating tour. How, then, can we give a short description of the crossings? We show that the problem is equivalent to finding a minimum-cost connected integral flow. We specify a small set of connections across a cut and approximate the distribution of the flow along it. We predict this distribution from local averages of arc displacements. For fixed accuracy, an entropy argument bounds the cumulative change in the averages over $L$ levels of a dissection by $O(\sqrt L)$ times the tour length.

The schemes extend to any fixed number of colors visited in a repeating cyclic order. For alternating tours of planar neighborhoods, we give an efficient PTAS for nearly disjoint disks of comparable radii and a quasipolynomial-time scheme for disks of arbitrary radii and bounded ply. For globally fat orthogonal polygons of ply two, both the ordinary and alternating problems are APX-hard. We also show that the excess over twice the minimum red--blue matching cost is NP-hard to approximate within any polynomial factor, even for points in the plane.

\end{abstract}

\par\vfill
\begingroup
  \small
  \setlength{\parskip}{1.9pt}
  \hypersetup{linktoc=page}
  \tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:1}
Let $R$ and $B$ be sets of red and blue points in $\R^d$, with $|R|=|B|=n/2$. The \emph{bichromatic traveling salesman problem} asks for a shortest tour that visits each point exactly once, alternating between red and blue. Equivalently, we seek a shortest Hamiltonian cycle in the complete bipartite graph on $R$ and $B$ with Euclidean edge lengths. This problem, also called the \emph{Euclidean bipartite TSP}, arises in motion planning for pick-and-place robots~\cite{cmr,ssm}.

The bichromatic TSP is NP-hard in the plane by reduction from Hamiltonicity in grid graphs~\cite{ips}. For the metric bipartite TSP, Anily and Hassin~\cite{ah} gave a $5/2$-approximation, later improved to $2$~\cite{cmr,frank,traub}. Baltz and Srivastav~\cite{bs} studied the Euclidean case. In 2001, Baltz~\cite[Chapter~6, p.~69]{baltz} asked whether this case admits a polynomial-time approximation scheme (PTAS).

Deleting an edge of an alternating tour leaves a bichromatic spanning tree. In the plane, a shortest such tree may have crossings, and finding a shortest \emph{noncrossing} bichromatic spanning tree is NP-hard~\cite{borgelt}. For points in general position, Akitaya et al.~\cite{akitaya} used a randomly shifted quadtree to construct a noncrossing bichromatic spanning tree of expected length $O(w\log n)$, where $w$ is the minimum length with crossings allowed. For the noncrossing variant that minimizes the length of the longest edge, Abu-Affash et al.~\cite{abcm} gave an $8\sqrt{2}$-approximation. Related work includes bichromatic networks on collinear points~\cite{bbbn} and bichromatic full Steiner trees~\cite{abcc}.

A bichromatic $t$-spanner is a subgraph of the complete bipartite graph that joins each $r\in R$ to each $b\in B$ by a path of length at most $t\|r-b\|$. For any fixed $t<3$, all $|R||B|$ edges may be necessary~\cite{bose}. Indeed, if the two color classes lie in small disks far apart, any path replacing a missing edge must cross the gap at least three times. For $t=3+\eps$, Fung and T\'oth~\cite{ft} showed that $O(n/\sqrt{\eps})$ edges suffice in the plane.

For the ordinary Euclidean TSP, Arora~\cite{arora} and Mitchell~\cite{mitchell} gave polynomial-time approximation schemes based on shifted dissections and guillotine subdivisions, respectively. In fixed dimension $d$, Kisfaludi-Bak, Nederlof and W\k{e}grzycki~\cite{kbnw} obtained a $(1+\eps)$-approximation in time $2^{O_d((1/\eps)^{d-1})}\poly_d(n)$. A central ingredient in these schemes is a succinct description of how the pieces of a near-optimal tour fit together across a cut.

To see the difficulty posed by alternation, place red points at $(-1,i)$ and blue points at $(1,i)$ for $i=1,\ldots,t$. An ordinary tour can cross the $y$-axis just twice. Every alternating tour crosses it $2t$ times. Visiting the rows in order, red first in each row, gives a tour of length $O(t)$. Now restrict the crossings to $q$ portals on the axis, allowing any number of crossings per portal. Each portal is within $t/(8q)$ of at most $1+t/(4q)$ rows. If $t\ge4q$, at least half the rows are thus at distance at least $t/(8q)$ from every portal. The portions of the tour to the left of the axis alone have total length $\Omega(t^2/q)$. Even a constant-factor approximation therefore requires $\Omega(t)$ portals.

What can we say about the crossings without specifying them individually? Orient each tour edge from red to blue. For any region $C$, the net number of arcs leaving $C$ is
\begin{equation}\label{eq:1}
  b(C)=2\bigl(|R\cap C|-|B\cap C|\bigr).
\end{equation}
Thus the input determines the net flow across every cut. The challenge is to describe how this flow is distributed along the cut.

\subsection{Our Contributions}\label{subsec:1.1}
We answer the question in the affirmative in dimensions two and three by treating connectivity and transportation separately. Let $\opt$ denote the length of a shortest alternating tour. We assume $0<\eps\le 1/2$ without loss of generality.\footnote{We assume rational input of size polynomial in $n$, including $\eps$ and any transition lists or region descriptions. In general, our running times allow an additional factor polynomial in the input size.}

\begin{samepage}
\begin{theorem}[Approximation scheme]\label{thm:1}
For any fixed $d\ge 2$, we can compute an alternating tour in $\R^d$ of length at most $(1+\eps)\opt$ deterministically in time
\begin{equation}\label{eq:2}
   2^{O_d\left(\left(\eps^{-1}\sqrt{\log n\,\log(1/\eps)}\right)^{d-1}\right)}
       \poly_d(n).
\end{equation}
In the plane the running time is $(1/\eps)^{O(1/\eps^2)}\poly(n)$, giving an EPTAS.
In three dimensions it is $n^{O((1/\eps^2)\log(1/\eps))}$, giving a PTAS.
For every fixed $d\ge4$ we obtain a quasipolynomial-time approximation scheme (QPTAS).
\end{theorem}
\end{samepage}

\topic{Tours with neighborhoods}
In the planar \emph{bichromatic TSP with neighborhoods} (TSPN), we are given $n$ regions, half red and half blue. We choose one point in each region and seek a shortest alternating tour of the chosen points. For disks, the guarantees depend on the radii and on the \emph{ply}, the maximum number of disks containing a common point.
\begin{itemize}[itemsep=2pt,topsep=4pt]
\item For nearly disjoint disks of comparable radii, in the sense of Dumitrescu and Mitchell~\cite{dmn}, we give an EPTAS (Theorem~\ref{thm:17}).
\item For disks of arbitrary radii and bounded ply, we give a QPTAS (Theorems~\ref{thm:17} and~\ref{thm:20}). In particular, this covers pairwise disjoint disks of arbitrary radii.
\item For arbitrary radii, we obtain an EPTAS if the disks remain pairwise interior-disjoint after concentric enlargement by a fixed factor $1+\lambda>1$ (Corollary~\ref{thm:18}).
\end{itemize}
We also prove that both ordinary and bichromatic TSPN are APX-hard for globally fat simple orthogonal polygons of constant complexity and ply at most two (Theorem~\ref{thm:21}). The hardness holds even when each polygon $P$ contains a disk of radius $\operatorname{diam}(P)/6$ and all these disks are pairwise disjoint.

\subsection{Geometric ideas and extensions}\label{subsec:1.2}
Orienting the edges of an alternating tour as in~\eqref{eq:1} gives a connected integral flow with two units of supply at each red point and two units of demand at each blue point. Without the connectivity requirement, doubling a minimum-cost red--blue perfect matching gives an optimal flow, but leaves $n/2$ components.

The key observation is that \emph{any} connected integral flow with these supplies and demands yields an alternating tour of no greater length (Lemma~\ref{thm:4}). This holds even if the flow uses auxiliary vertices or arcs joining points of the same color. Thus we may set aside a tree of arcs to certify connectivity and solve an ordinary transportation problem for the residual demands. Our dynamic program uses a different description for each of these two tasks.

\topic{Connectivity}
We record how the tree connects a small set of portals on the boundary of each box. A short edge whose endpoints are separated high in the dissection may require a long detour to a portal. We use a light spanner of constant stretch to provide connections for these edges. Using a link in both directions preserves all divergences. The expected cost of the extra links is small, and the number of components to be recorded at a box is independent of the depth of the dissection (Section~\ref{sec:4}).

\topic{Transportation}
We represent the flow across a box boundary by a signed measure, positive at exits and negative at entrances. Moving one unit from $x$ to $y$ on the boundary can be paid for by adding a segment of length $\|x-y\|$ on each side. Thus we measure the error by the cost of transporting the discrepancy. Each boundary measure enters the demands of a box and its parent with opposite signs. When we add the local demands these terms cancel, so even fractional descriptions suffice. One integral transportation problem completes the chosen connections (Section~\ref{sec:3}).

To predict the flow, we first compute a measure $\mu$ on the input points using a second spanner and a matching. We prove that the length of each arc of some near-optimal flow can be assigned to nearby points so that the total assigned to $x$ is at most $(2/\eps)^{O_d(1)}\mu(x)$. Local averages of the arc displacements with respect to $\mu$ predict the flow on a finer boundary grid. We enumerate rounded averages and corrections to these predictions.

Bounding the error separately at each of the $L=O_d(\log n)$ levels would cost a factor of $L$. Instead we split each displacement into its positive and negative parts in each coordinate. An entropy estimate bounds the sum of the changes in the averages by $O_d(\sqrt{L\log(1/\eps)})$ times the flow length. For fixed accuracy, the resulting descriptions use $O_d(L^{(d-1)/2})$ bits per box, apart from logarithmic overhead. In three dimensions this is only $O(\log n)$ bits (Sections~\ref{sec:5}--\ref{sec:7}).

\topic{More colors}
Schibler, Suri and Xue~\cite{ssx} proved planar APX-hardness for an unbounded number of colors and asked about a fixed number. Our schemes apply to any fixed number of equally frequent colors, in a given or optimized repeating order. More generally, each point has entry and exit states from a fixed set. The exit state at one point must equal the entry state at the next. We treat tours and paths, and give a separate planar PTAS when the transition at each point can be chosen from a list (Sections~\ref{sec:8} and~\ref{sec:9}).

\topic{Choosing the service points}
A region may meet several boxes of the dissection, but we must choose exactly one point in it. We discretize each region into a finite set of candidates. If a region has candidates both inside and outside a box, the dynamic program records whether it selects a candidate inside. A random shift and a packing argument bound the number of regions for which a box must record this choice (Section~\ref{sec:10}).

\subsection{The cost of a single tour}\label{subsec:1.3}
Let $\Mrb$ be the minimum cost of a perfect red--blue matching. Every alternating tour decomposes into two such matchings, so $\opt\ge2\Mrb$. How well can we approximate the excess $E^*=\opt-2\Mrb$?
\begin{theorem}[Excess]\label{thm:2}
For each fixed positive integer $a$, it is NP-hard in the plane to find an alternating tour $T$ with $\operatorname{len}(T)-2\Mrb\le 2^{n^a}E^*$. This holds for integer coordinates and $E^*>0$, even if the unique optimum matching is given and consists of mutual nearest neighbors. For any given polynomial factor, the coordinates may be polynomially bounded, with the bound depending on the factor.
\end{theorem}
For orthogonally translated copies, the excess admits an $(11/4+\zeta)$-approximation for any fixed rational $0<\zeta<1$ (Section~\ref{sec:12}). For total length we obtain the following lower bounds.
\begin{theorem}[Translated copies]\label{thm:3}
Fix $d,k\ge2$, set $s=16d(k-1)$, $\mathbf u=(1,\ldots,1)$, and let color $i$ consist of $sP+i\mathbf u$, $0\le i<k$, for finite $P\subset\Z^d$. For the repeating order $0,\ldots,k-1$, or with the order optimized, there is no FPTAS unless $\mathrm P=\mathrm{NP}$. Under the Satisfiability Hypothesis (SH), for every fixed $0<\gamma<1$ no deterministic approximation scheme runs in time
\begin{equation}\label{eq:3}
  2^{O\left(n^{\gamma(1-1/d)}+(1/\eps)^{\gamma(d-1)}\right)}.
\end{equation}
Both claims hold even if the $k$ copies of each site must be visited consecutively.
\end{theorem}
In particular, SH excludes an exact algorithm with exponent $O(n^{\gamma(1-1/d)})$ and a scheme with exponent $O((1/\eps)^{\gamma(d-1)})$, up to polynomial factors. The hypothesis~\cite{mit,sh}, stated in Section~\ref{subsec:11.3}, allows logarithmic savings in the exponent.

\section{Connected transportation}\label{sec:2}
Labeled points may coincide. A two-point tour uses its edge twice. A flow is a multiset of directed unit arcs, with parallel and opposite copies permitted. Its divergence $\dv X$ is outdegree minus indegree. Connectivity refers to the underlying undirected graph on all required vertices and the auxiliary vertices used. Geometric intersections alone introduce no adjacency. Set $b=2\one_R-2\one_B$ and extend $b$ by zero to auxiliary vertices.

\begin{lemma}[Tour recovery]\label{thm:4}
In any metric the minimum cost of a connected integral flow with divergence $b$ equals $\opt$. Auxiliary vertices are allowed. Recovery of a tour takes polynomial time in the number of arc copies.
\end{lemma}
\begin{proof}
Orient a tour from red to blue. Conversely, pair incoming and outgoing half-edges at every vertex as long as possible. At each red vertex pair the two remaining outgoing half-edges, and at each blue vertex pair the two remaining incoming ones. Call these last pairs exceptional.

The pairs define closed walks on the undirected copies. If several walks remain, two meet by connectivity. Choose one pair from each at a common vertex. If both pairs are ordinary, exchange their outgoing half-edges as in Figure~\ref{fig:1}. If one is exceptional, exchange one of its half-edges with the half-edge of the same kind in the other pair. Each exchange merges two walks and preserves the number and kind of exceptional pairs. There is at most one exceptional pair at any vertex.

On the resulting single walk the sense of traversal relative to the arc directions changes exactly at the exceptional pairs. Their colors therefore alternate. Reading just these visits and shortcutting gives the assertion.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.87cm,y=.87cm,font=\small,
  link/.style={draw=ink,line width=.82pt,-{Stealth[length=2.1mm]}},
  pairing/.style={draw=accentarc,line width=1.28pt,line cap=round}]
  \foreach \j in {0,1}{
    \begin{scope}[xshift=\j*6.10cm]
      \foreach \i/\h in {1/2,2/0}{
        \node[redsite,label=left:$r_{\i}$] (r\i) at (0,\h) {};
        \node[bluesite,label=right:$b_{\i}$] (b\i) at (4,\h) {};
        \draw[link] (r\i)--(b\i);
      }
      \draw[link] (r1)--(1.64,1.18);
      \draw[link] (r2)--(1.64,.82);
      \draw[link] (2.36,1.18)--(b1);
      \draw[link] (2.36,.82)--(b2);
      \node at (2,1.55) {$v$};
      \ifnum\j=0
        \draw[pairing] (1.64,1.18) to[bend right=24] (2.36,1.18);
        \draw[pairing] (1.64,.82) to[bend left=24] (2.36,.82);
        \node at (2,-.55) {Two walks};
      \else
        \draw[pairing] (1.64,1.18)--(2.36,.82) (1.64,.82)--(2.36,1.18);
        \node at (2,-.55) {One walk};
      \fi
    \end{scope}
  }
\end{tikzpicture}
\caption{Exchanging two ordinary pairs at $v$ changes the walk decomposition without changing a single arc.}\label{fig:1}
\end{figure}

For a signed measure $z$ of total zero on a finite metric space, $\W{z}$ denotes minimum transportation cost from $z^+$ to $z^-$. With a norm $p$ we use $\Wp{z}$. Flows of divergence $z$ give the same minimum by path decomposition and shortcutting. The cost is subadditive, integral demands admit an integral optimum, and linear programming duality gives
\begin{equation}\label{eq:4}
  \W{z}=\sup_{\Lip(f)\le1}\int f\dd z.
\end{equation}
The dual constraints are $f(x)-f(y)\le\dist(x,y)$ for all ordered pairs. One may extend $f$ by taking the minimum of $f(x)+\dist(x,\cdot)$ over the original domain. Coincident labels can be kept separate at zero distance.

On the complete graph of input labels the lemma implies
\begin{equation}\label{eq:5}
  \opt=\min_T\bigl(\length(T)+\W{b-\dv T}\bigr),
\end{equation}
where $T$ ranges over oriented spanning trees. Indeed, retain a tree of an optimal oriented tour, or complete a proposed tree by integral transport. Without connectivity the cost is $2\Mrb$, by scaling the assignment problem.

\begin{corollary}[Tree distances]\label{thm:5}
On the minimal weighted subtree spanning the labels, $\opt=2\sum_e w_e\max(1,|\Delta_e|)$, where $\Delta_e$ is the red minus blue count on one side of edge $e$ of length $w_e$.
\end{corollary}
\begin{proof}
Routing on tree paths forces net flow $2\Delta_e$. A balanced cut requires at least one copy in each direction. Use these two copies on balanced cuts and exactly the forced directed copies elsewhere. Subtracting child cut equations from the parent equation gives the required divergence at every vertex. Apply Lemma~\ref{thm:4}, adding zero-length twigs if needed.
\end{proof}
For the many-visits TSP, Cosmadakis and Papadimitriou~\cite{cp} ensure connectivity with a spanning Eulerian digraph, and Berger et al.~\cite{bkmv} use a directed spanning tree. Both algorithms solve a transportation problem for the remaining degrees. For \emph{Connected Flow}, Mannens et al.~\cite{mnss} store, for each bag of a tree decomposition, the in- and out-degrees of its vertices and the partition induced by the weakly connected components of the partial solution.

Sitters~\cite[Definition~4]{sitters} uses boundary data similar to those in Section~\ref{subsec:3.2} for a subproblem of Euclidean capacitated vehicle routing. For $m$ paths from $s$ to $t$, he records the inflow and outflow at each portal of a square and which portals lie in the same component inside the square. Friggstad et al.~\cite{fgmrs} use \emph{pairing flows} to count path segments between ordered pairs of portals. For paths from $s$ to $t$, a square containing neither terminal has zero net outflow. Orienting each edge of an alternating tour from red to blue gives net outflow $2(|R\cap S|-|B\cap S|)$ from a square $S$.
\section{A dissection with two kinds of boundary data}\label{sec:3}

\subsection{Preprocessing}\label{subsec:3.1}
All logarithms are to base two unless denoted by $\ln$. The degree of $\poly_d$ depends only on $d$.

Put $\eta=1/\lceil100/\eps\rceil$. For $1/\eps>n$, enumerate feasible orders and compare them on the original coordinates with the rational norm below. Its distortion is at most $1+\eta$. This takes time $n!\,\poly_d(n,1/\eta)$, which fits~\eqref{eq:2} since $n\log n=O(\eps^{-1}\sqrt{\log n\,\log(1/\eps)})$ in this case. Henceforth $1/\eps\le n$. Let $D$ be the largest coordinate span. The case $D=0$ is trivial. Translate into $[0,D]^d$, round to a grid of spacing $\eta D/(100dn)$ and add $i/(4n)$ grid spacings to the first coordinate of label $i$, $0\le i<n$. After scaling by $4n$ in grid units and translating, all points are distinct integer points in $[1,M-1]^d$, where $M$ is a power of two of order $O_d(n^2/\eta)$. Before scaling, the length of each order changes by at most twice the sum of displacements, at most $\eta\opt_{\mathrm{orig}}$ since $\opt_{\mathrm{orig}}\ge D$. From now on $\opt$ refers to the rounded, scaled instance with label set $P$.

Use a rational norm $p$ with
\begin{equation}\label{eq:6}
  \norm{x}_2\le p(x)\le (1+\eta)\norm{x}_2.
\end{equation}
Take the maximum of $(1+\eta)\langle y,x\rangle$ over the points of the lattice of spacing $\eta/(10d)$ in the unit ball. Rounding a unit vector towards zero loses at most $\eta/10$ in its scalar product with that vector. The symmetric set of functionals has size $(O(d/\eta))^d$. For an arc $e=uv$ use $\ell_e=\norm{v-u}_1$, and write $\ell(X)$ and $p(X)$ for lengths summed over copies.

Choose the lower corner of a side-$2M$ cube independently in each coordinate from $\{-M+1/2,\ldots,-1/2\}$ in steps of one. Bisect all coordinates recursively down to side one. Put $L=1+\log(2M)=O_d(\log n)$. There are $M^d$ shifts and $O_d(M^d)$ boxes per shift. We analyze a uniform shift and enumerate all shifts. At each nonroot side $s$ the offset is uniform modulo $s$ on half-integers. Thus
\begin{equation}\label{eq:7}
  \Pr[u,v\text{ in different side-}s\text{ boxes}]\le\min(1,\ell_e/s).
\end{equation}

\subsection{Boundary measures and connectivity certificates}\label{subsec:3.2}
For a box $C$, an arc $e=uv$ with exactly one endpoint inside has a unique exit $y$ seen from that endpoint. Define $\beta_C(e)=\delta_y$ if $u\in C$ and $-\delta_y$ if $v\in C$. In all other cases put $\beta_C(e)=0$. Extend by addition. In particular $\beta_C(X)(\partial C)=(\dv X)(C)$. A transit through a box containing neither endpoint, such as $D$ in Figure~\ref{fig:2}, contributes no boundary data.

A straight arc can be decomposed into local pieces. Follow the successive exits of boxes on the $u$-chain strictly below the least common ancestor of the two leaves, join to the corresponding exit on the $v$-chain, then follow that chain in reverse to $v$. Nesting and convexity give segment order. Count a zero-length link whenever two distinct copies coincide. The sum of the piece costs is exactly $p(v-u)$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.85cm,y=.85cm]
  \fill[boxline!10] (0,2) rectangle (2,4);
  \draw[boxline!64,line width=.45pt] (0,1)--(2,1) (1,0)--(1,2)
    (2,3)--(4,3) (3,2)--(3,4);
  \draw[boxline!90,line width=.6pt] (2,0)--(2,4) (0,2)--(4,2);
  \draw[boxline!78!black,line width=.85pt] (0,0) rectangle (4,4);
  \draw[accentarc,line width=1.2pt,-{Stealth[length=3mm]}]
    (.45,1.34) node[below,black] {$u$} -- (3.55,3.60) node[above,black] {$v$};
  \node at (.58,3.46) {$D$};
  \foreach \x in {1,2,3}
    \node[bluesite,minimum size=4.9pt] at (\x,{1.34+(\x-.45)*2.26/3.1}) {};
  \node[bluesite,minimum size=4.9pt] at ({.45+(2-1.34)*3.1/2.26},2) {};
  \node[anchor=west,text width=6.8cm,align=flush left] at (4.65,2)
    {The parent pays for the segment between its two endpoint children.
     The intervening child $D$ has $\beta_D(e)=0$.};
\end{tikzpicture}
\caption{The exit convention. Only ancestors of endpoint leaves contribute.}\label{fig:2}
\end{figure}

The algorithm receives the following objects, constructed later. Each nonroot box $C$ has a list $\mathcal L_C$ of rational signed boundary measures of total $b(C)$. The root list is $\{0\}$. Separately each nonroot boundary has a regular grid of portals of mesh $s/K$, with an integer $K$. There are $O_d(K^{d-1})$ portals. Different boxes use different labels at coincident positions. Finally $J$ is a fixed network of bidirectional links, with each component containing a terminal. Include isolated terminals.

Choose $\sigma_C\in\mathcal L_C$ and a subset of active portals at each boundary. The module of $C$ contains its own active portals and those of its children, or, at a leaf, its own active portals and its terminal if present. The root has no portals of its own. A portal belongs to exactly two modules. Let $T_C$ be a collection of actual directed arcs among the vertices of the module. On $v$ vertices allow up to $\max(0,v-1)$ distinct arcs. Write
\begin{equation}\label{eq:8}
 z_C(\sigma)=
 \begin{cases}
 \sum_{D\in\ch(C)}\sigma_D-\sigma_C,& C\text{ internal},\\
 \sum_{x\in P\cap C} b(x)\delta_x-\sigma_C,& C\text{ a leaf}.
 \end{cases}
\end{equation}
The objective is
\begin{equation}\label{eq:9}
  p(J)+\sum_C\Bigl[p(T_C)+\Wp{z_C(\sigma)-\dv T_C}\Bigr].
\end{equation}
Require $J\cup\bigcup_C T_C$ to connect all terminals and all active portals. Measures may be supported away from portals. A local transportation plan can use every atom in its demand, including those away from the module vertices.

\begin{lemma}[Integral recovery and comparison]\label{thm:6}
Every feasible choice yields a tour costing at most~\eqref{eq:9}. Conversely, suppose boundary measures $\beta$ of the required totals, with zero at the root, give local flows of divergence $z_C(\beta)$. Some designated arcs of each flow lie in its module, and together with $J$ these arcs certify the required connectivity. If the sum of all local flow costs is $W_0$, the minimum in~\eqref{eq:9} is at most
\[
  p(J)+W_0+2(1+\eta)\sum_{C\ne\mathrm{root}}\min_{\sigma\in\mathcal L_C}\W{\beta_C-\sigma}.
\]
\end{lemma}
\begin{proof}
Put $T=\bigcup_C T_C$ with multiplicities. Summing~\eqref{eq:8} cancels each nonroot measure. By subadditivity the residual costs pay for a single optimal integral transportation plan for $b-\dv T$ on terminals and active portals. Use this plan, $J$ and $T$ in Lemma~\ref{thm:4}. The integral plan is computed anew. This allows the table to use rational masses without preserving a local integrality invariant.

For comparison, retain an oriented copy of a spanning forest of the designated arcs in each module. This preserves all connections and meets the arc budget. The remaining local arcs pay for the residual demands with $\beta$ in place of $\sigma$. Replacing a measure affects its own box and its parent only, giving the factor $2(1+\eta)$ by~\eqref{eq:6}.
\end{proof}

\subsection{The dynamic programming algorithm}\label{subsec:3.3}
Name each component of $J$ and fix one distinguished name $o$. Identification of equal names is used only for connectivity. Each terminal keeps its physical location in the metric calculations. The bag at $C$ contains $o$, names with terminals both in $C$ and outside $C$, its active boundary portals, and at an occupied leaf its terminal name. Let $w$ bound the number of possible bag vertices before choosing activity. Write $S=\max_C|\mathcal L_C|$.

A state consists of $\sigma_C$, the active subset, and a partition of the bag. The partition describes connectivity using the identifications and the chosen module arcs in the subtree. Include all terminal names of $C$ and $o$, even if isolated. Every processed component must meet the bag. No component disjoint from it could later reach $o$, since a shared name occurs in each relevant child bag and external access to a module is through its own portals. The stored cost excludes $p(J)$.

Given child states and the parent measure and activity, start on the union of the bags. Join names that agree, insert the child partitions and include the remaining vertices as singletons. At a leaf start with singletons. Process the possible directed arcs of the module in a fixed order. Either skip an arc or take it once, charge its length, join its ends, and update the count and divergence vector on module vertices. Disallow counts over the budget. After the last arc add the residual cost in~\eqref{eq:9}, reject a component missing the parent bag, then restrict to that bag. The root must have one block. An empty module has only the empty choice. This implements the stated invariant by induction. Traceback recovers the certificates and the plan in Lemma~\ref{thm:6}.

\paragraph{Single-exponential dependence on width.}
We give the rank reduction~\cite{rank} since a factor $\log w$ would affect our bounds. On a nonempty current vertex set $U$, index columns by cuts with a fixed element on the first side, allowing the second side to be empty. The row of a partition indicates which cuts split no block. The dot product of two rows over $\mathbb F_2$ is one exactly when their join connects $U$. Indeed if the join has $a$ blocks the rows agree on $2^{a-1}$ common one-entries. In order of increasing cost keep only rows independent of those already kept. Against a fixed completing partition every discarded successful row has a successful retained replacement of no greater cost. There are at most $2^{|U|-1}$ retained rows.

Apply this reduction separately for fixed nonpartition data at every box and after each local arc decision, including count and divergence during the local computation. For the latter reduction fix the boundary data of all incident modules as well. The future arcs and the outside solution of any successful completion induce the completing partition. A replacement preserves their success and the residual charge since the divergence agrees. A component lost at a later restriction would have no route to $o$ in that completion, a contradiction. This proves preservation through repeated reductions. Interior divergence vectors have $\ell_1$ norm at most twice the module size, giving $2^{O_d(w)}$ possibilities by signs and weak compositions. Thus the time per box is
\begin{equation}\label{eq:10}
  2^{O_d(w)} S^{2^d+1}
\end{equation}
times a polynomial in $n$ and the size of the local data.

\section{Connectivity at a cost independent of the number of levels}\label{sec:4}
We use two greedy spanners. In the metric $p$ process pairs in nondecreasing distance with
deterministic tie-breaking. Insert a pair when its current distance exceeds $1+\alpha$ times its length.
This gives stretch $1+\alpha$. A norm ball in $\R^d$ is covered by at most $5^d$ balls of half its radius by a
maximal packing. The doubling-metric lightness theorem~\cite{blw} therefore bounds the total $\ell_1$ length
by $(2/\alpha)^{O_d(1)}\opt$ for $0<\alpha\le 1/2$, using \eqref{eq:6} and the spanning-tree lower bound. Let $H$ have
$\alpha=1/2$, and let $G$ have $\alpha=\eta$. Only $H$ enters the construction of $J$.

For terminal pair $e$ write $S_e$ for the side of the least common ancestor of the endpoint leaves.
Call $e$ exceptional when $S_e>A\ell_e$, where $A\ge 2$. By testing separation at the largest dyadic side
at most $A\ell_e$,
\begin{equation}\label{eq:11}
 \Pr[e\text{ exceptional}]\le 2/A.
\end{equation}
The event is empty when that side reaches the root.

\begin{lemma}[Fixed connections]\label{thm:7}
For a power of two $B\ge 2$ one can construct a bidirectional
network $J$ containing both directions, possibly subdivided, of the exceptional edges of $H$. Every
component contains a terminal, $\E p(J)\lesssim_d(A^{-1}+B^{-1})\opt$, and at most $O_d(B^{d-1})$ components
have terminals on both sides of any box boundary.
\end{lemma}

\begin{proof}
The two copies of the exceptional edges cost $O_d(\ell(H)/A)$ in expectation. For each such
edge mark every exit on both endpoint chains. At a tie select one incident face. Its supporting
plane first appears at the split of a unique ancestor of the endpoint box, say of side $S$. Tile that
split face in this ancestor by $(d-1)$-cubes of side $S/B$. Assign each mark to an incident tile there.
For each plane, introducing ancestor and tile, join the assigned marks by a minimum spanning
tree in $p$ and add both directions of its edges. Subdivide each original edge and its reverse at their
own marks. Repeated marks at the same position on one edge may be identified. Distinct edges
meet only via explicit links, possibly of length zero.

Fix a half-integer coordinate plane and condition on the shifts parallel to it. The multiset
$Y$ of intersections with all edges of $H$ is independent of the perpendicular shift. The possible
tile grids are nested, with common origin in the tangential coordinates. At tile boundaries allow
one symbolic copy in each incident orthant, using consistent signs at every scale. This represents
all ties with at most $2^{d-1}|Y|$ copies. For dyadic $u$ let $b_u$ be the sum over occupied $u$-tiles of the
number of occupied children minus one per occupied tile. Telescoping gives $\sum_u b_u\le 2^{d-1}|Y|$. The
total cost of trees within tiles of side $t$ is at most $O_d(\sum_{u\le t}u b_u)$. Join representatives of occupied
children recursively, paying $O_d(u)$ per join. Restriction to any subset can only decrease the branch
counts. For fixed $S$ a tile belongs to just one introducing ancestor, with ties represented as above.

The probability of introduction at side $S$ is at most $2/S$, by counting perpendicular offsets,
including the root case. Putting $t=S/B$, the expected cost on this plane is at most
\[
 \frac{O_d(1)}{B}\sum_t\frac{1}{t}\sum_{u\le t}u b_u
 \lesssim_d B^{-1}\sum_u b_u\lesssim_d |Y|/B.
\]
All half-integer planes together count $\ell(H)$ intersections. This proves the cost bound.

An edge wholly inside $C$ lies in its interior, so all its marks are introduced in $C$ or a descendant.
Each other mark in such a group comes from an edge with an endpoint in that introducing ancestor.
A component cannot pass from a wholly internal edge to a wholly external one without an edge
having just one endpoint in $C$. Each such edge has a mark on $\partial C$. The introducing side for each
face is at least twice the side of $C$, so only $O_d(B^{d-1})$ groups meet its faces, including ties. All
marks in one group are connected. The construction uses only actual endpoint chains and their
trees, hence takes polynomial time.
\end{proof}

\begin{lemma}[Separating the two uses of the boundary]\label{thm:8}
Let $X$ be a connected integral flow of
divergence $b$ on terminal pairs, fixed before the shift, with $\ell(X)=O_d(\opt)$. For each shift let $V$
be the minimum of \eqref{eq:9}. Then
\begin{align}
 \E V &\le p(X)+2(1+\eta)\E\sum_{C\ne\mathrm{root}}
                \min_{\sigma\in\Lset_C}\W{\beta_C(X)-\sigma}\notag\\
 &\quad+O_d\left(A^{-1}+B^{-1}+\frac{\log(2A)}{K}\right)\opt.\label{eq:12}
\end{align}
The same proof works if only a designated subforest of $X$ is needed for connectivity, with the other
connections supplied separately.
\end{lemma}

\begin{proof}
Decompose each arc into the straight pieces of Section~\ref{sec:3}. The local divergence is $z_C(\beta(X))$
by the signs of successive exits. For a nonexceptional arc move each exit to a closest portal of
its own box. At an exit of a side-$s$ box the displacement is $O_d(s/K)$. It affects two local pieces.
An arc has at most two exits at a given side. By \eqref{eq:7} the expected sum of these displacements,
counting only nonexceptional occurrences of a fixed arc, is at most
\begin{equation}\label{eq:13}
 \frac{O_d(1)}{K}\sum_{s\le A\ell_e}s\min(1,\ell_e/s)
       \lesssim_d\frac{\ell_e\log(2A)}{K}.
\end{equation}
Here and below side sums are dyadic. The sum for $s\le\ell_e$ is geometric. The sum for $s>\ell_e$ uses at
most $1+\log A$ terms.

Keep the exact pieces of an exceptional arc for local transportation. For its connection use a
shortest path in $H$ between its endpoints. Each exceptional edge of this path is already connected
in $J$. For each remaining edge $f$ add its portal route in both directions, using identical portals.
This adds zero divergence within each module. Deterministically, the sum of the sides on the two
endpoint chains of $f$ is $O(A\ell_f)$, so the added cost is $O_d((1+A/K)\ell_f)$. The path has $\ell_1$ length
$O_d(\ell_e)$ by stretch and norm comparison. Equation~\eqref{eq:11} bounds the expected additional cost for $e$
by $O_d((1/A+1/K)\ell_e)$. No independence of path-edge events is needed.

Designate all portal routes, including the added ones, and activate exactly their portals. These
routes and $J$ connect the original endpoints and every activated portal. The new boundary
measures $\beta'$ differ from $\beta(X)$ by moving the nonexceptional exits. If the total displacement is $D_0$,
then $\sum_C\W{\beta'_C-\beta_C(X)}\le D_0$, and the original pieces increase in cost by at most $2(1+\eta)D_0$.
Apply Lemma~\ref{thm:6} with $\beta'$, then use the triangle inequality, \eqref{eq:13} and Lemma~\ref{thm:7}. One can equally well
snap and reconnect only the arcs of a designated forest.
\end{proof}

\section{A reference measure determined by the input}\label{sec:5}
Route an oriented optimal tour on shortest paths of $G$. The resulting flow $X_0$ satisfies $p(X_0)\le
(1+\eta)^2\opt$. Retain one oriented unit of each edge of a spanning tree $T_0$ of its support. Use
simple paths and fix both $X_0$ and $T_0$ before the shift. Let $F$ consist of two copies of a minimum $\ell_1$
red--blue matching oriented from red to blue and both directions of each edge of $G$. Define
\begin{equation}\label{eq:14}
 \mu(x)=\sum_{e\in F:\,x\text{ incident to }e}\ell_e,\qquad
 \mu(P)=2\ell(F)\le (2/\eta)^{O_d(1)}\opt.
\end{equation}
The inequality uses lightness and the two matchings in a tour. The measure is positive and
computable. We have $\dv F=b$ and $T_0\le F$ as multisets.

\begin{lemma}[Local assignment]\label{thm:9}
There exists a shift-independent integral flow $X$ on terminal pairs
with $\dv X=b$, $T_0\le X$, $p(X)\le p(X_0)+\eta\opt$ and $O(n^2)$ arc copies. Each arc copy $e=uv$ has
fractions $\theta_{e,x}\ge 0$ summing to one over $x$, such that for some $K'=(2/\eta)^{O_d(1)}$,
\begin{equation}\label{eq:15}
 \theta_{e,x}>0\implies \|x-u\|_\infty\le 26\ell_e,\qquad
 \sum_e\ell_e\theta_{e,x}\le K'\mu(x).
\end{equation}
\end{lemma}
\begin{proof}
Let $R_0=X_0-T_0$, $H_0=F-T_0$. The flow $Z=R_0\cup\overleftarrow{H_0}$ is a circulation. Let $\nu(x)$ be the
total $\ell_1$ length leaving $x$ in $Z$. Then $\nu(P)\le\ell(X_0)+\ell(F)\le (2/\eta)^{O_d(1)}\opt$.

Use $3^d$ auxiliary nested grids with shifts chosen coordinatewise from $0,U/3,2U/3$ for a power
of two $U>48dM$, and sides $U$ down to $1/2$. Use half-open cubes. At each scale the three shifts
are equally spaced modulo the side. An infinity ball of radius $2\ell$, $1\le\ell\le dM$, fits in a cube of
side at most $24\ell$ in one grid. Choose a dyadic side in $(12\ell,24\ell]$ and avoid the at most one offset
meeting the coordinate interval in each direction.

Call a cube overloaded if $\nu(C)>K_0\mu(C)$ and let $\Omega$ be the terminals in any overloaded cube.
The maximal overloaded cubes of one grid are disjoint, so
\begin{equation}\label{eq:16}
 \mu(\Omega)\le 3^d\nu(P)/K_0.
\end{equation}
Off $\Omega$ the singleton bound holds. Decompose $Z$ into directed cycles and mark arcs whose tail lies
in $\Omega$. In a maximal run of marked arcs from $u$ to $v$, let $R'$ denote the copies from $R_0$ and $H'$ the
forward versions of the reversed copies. Then $\dv R'-\dv H'=\delta_u-\delta_v$. Replace $R'$ by $H'$ and the
chord $uv$ as in Figure~\ref{fig:3}. Omit the chord for a wholly marked cycle or equal endpoints. The triangle inequality
bounds the cost increase by $2p(H')$. Each charged forward copy has head in $\Omega$ and is charged once.
The increase is at most $2(1+\eta)\mu(\Omega)\le\eta\opt$ for $K_0=(2/\eta)^{O_d(1)}$ large enough. Restore $T_0$. The
number of copies is at most twice $|X_0|+|F|$ since there is at most one chord per run.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.14cm,y=1.23cm,font=\small,
  runpoint/.style={circle,draw=cool,fill=cool!11,inner sep=1.9pt,line width=.52pt},
  runforward/.style={draw=ink,-{Stealth[length=2.3mm]},line width=.78pt},
  runreverse/.style={runforward,dashed,draw=reversearc,line width=.95pt}]
  \foreach \row in {0,1}{
    \foreach \i in {0,...,4}{\node[runpoint] (x\row\i) at (\i,\row) {};}
    \node[bluesite,minimum size=5.9pt] (x\row5) at (5,\row) {};
    \node[left] at (x\row0.west) {$u$};
    \node[right] at (x\row5.east) {$v$};
  }
  \node[anchor=east] at (-.75,1) {Run in $Z$};
  \node[anchor=east] at (-.75,0) {Inserted arcs};
  \foreach \i/\j in {0/1,2/3,4/5}{\draw[runforward] (x1\i) -- (x1\j);}
  \foreach \i/\j in {1/2,3/4}{
    \draw[runreverse] (x1\i) -- (x1\j);
    \draw[runreverse] (x0\j) -- (x0\i);
  }
  \draw[-{Stealth[length=3mm]},draw=accentarc,line width=1.18pt] (x00) to[bend right=12] (x05);
\end{tikzpicture}
\caption{A maximal run of marked arcs in $Z$ (top) and the arcs inserted in place of $R'$ (bottom).
The dashed arcs reverse direction, and the new chord $uv$ ends outside $\Omega$.}\label{fig:3}
\end{figure}

Assign each unmarked $R_0$ arc to its tail, using at most $K_0\mu(x)$. The restored tree and the
inserted forward copies together use at most $\mu(x)$ at a tail. For each remaining chord $e=uv$, we have
$v\notin\Omega$, so we can charge the chord to a neighborhood of $v$. Choose a grid cube $B_e$ as above containing the radius $2\ell_e$ ball about $v$.
It is not overloaded. Charge the first $\ell_e$ units of the run to the tails of their arcs, using a partial
last arc if necessary. These tails are within $\ell_e$ of $u$, hence in $B_e$. Different runs charge disjoint
copies.

For any subset $I$ of chords assigned to a single grid, the distinct maximal cubes among their
$B_e$ are disjoint. The preceding charges give
\[
 \sum_{e\in I}\ell_e\le
 \nu\left(\bigcup_{e\in I}B_e\right)\le K_0\mu\left(\bigcup_{e\in I}B_e\right).
\]
These are the max-flow cut inequalities for assigning supply $\ell_e$ to terminals of $B_e$ with capacity
$K_0\mu(x)$. Divide assigned amounts by $\ell_e$. A recipient is within $26\ell_e$ of $u$. Summing over the grids
proves \eqref{eq:15} with $K'=1+(1+3^d)K_0$.
\end{proof}

Only $F$ and $\mu$ are used by the algorithm. The proof uses the common submultiset $T_0$ only to
protect its arcs. It can be a forest in the application to several layers.

\section{Predicting the boundary flow}\label{sec:6}
Fix $X$ and the assignment of Lemma~\ref{thm:9} before drawing the shift. Put $W=\ell(X)$ and $\Lambda=
\ln(eK'\mu(P)/W)$, where $e$ in this expression is Euler's number. Then $\Lambda\ge 1$ by \eqref{eq:15}. Since $X$ is
connected, Lemma~\ref{thm:4} and its cost bound give $\opt\le W\lesssim_d\opt$, whence $\Lambda=O_d(\log(2/\eta))$. We
use the following statement also for layers, where $W$ may be smaller.

\begin{lemma}[Boundary lists]\label{thm:10}
For a dyadic integer $m\ge 2$ there are computable lists of signed
measures of total $b(C)$ with
\begin{align}
 |\Lset_C| &\le (nMm)^{O_d(1)}2^{O_d(m^{d-1})},\label{eq:17}\\
 \E\sum_{C\ne\mathrm{root}}\min_{\sigma\in\Lset_C}\W{\beta_C(X)-\sigma}
 &\lesssim_d W\left(\frac{\sqrt{L\Lambda}+\log(2m)}{m}+\frac{L}{m^2}\right).\label{eq:18}
\end{align}
Each entry has $O_d(m^{2(d-1)})$ atoms and polynomial decoding time in $n,M,m$. The construction
uses $b,\mu$ and the geometry alone. For $X$ empty use the single zero entry.
\end{lemma}

\subsection{Testing at multiple resolutions}\label{subsec:6.1}
Write $\Q_s$ for the nonroot boxes of side $s$. In $C\in\Q_s$ let $h=s/m$, $q=s/m^2$. All scale sums below
are dyadic. For $q\le r\le s$ let $\mathcal Z_{C,r}$ consist of the boundary nodes of the regular mesh of side $r$
aligned with $C$, counting shared nodes once. Put
\[
 \psi_{C,r,z}(x)=r\prod_{i=1}^d(1-|x_i-z_i|/r)_+,\qquad
 c_{C,r,z}=\int_{\partial C}\psi_{C,r,z}\dd\beta_C(X).
\]
Let $g_{C,r,z}$ be the gradient inside $C$, extended by zero outside. Choose a consistent incident one-sided
value on mesh planes. The functions inside the box and these gradients are supported in the
width-$r$ boundary strip. Write $k_C$ for the number of arcs with just one endpoint in $C$.

\begin{lemma}[Interpolation]\label{thm:11}
Arbitrary coefficient estimates $\widehat c_{C,r,z}$ determine a measure $\sigma_C$ on $\mathcal Z_{C,q}$
of mass $b(C)$ with
\begin{equation}\label{eq:19}
 \W{\beta_C(X)-\sigma_C}\lesssim_d qk_C+\sum_{r,z}|c_{C,r,z}-\widehat c_{C,r,z}|.
\end{equation}
\end{lemma}

\begin{proof}
Let $I_r f$ interpolate the nodal values multilinearly on each face, and let $I_{2s} f=f(z_0)$ for
a fixed corner. Adjacent faces agree on common subfaces. Fine interpolation reproduces every
coarser interpolant, so
\[
 I_q f=f(z_0)+\sum_{r,z}\frac{f(z)-I_{2r} f(z)}{r}\,\psi_{C,r,z}
 \quad\text{on }\partial C.
\]
Define $\sigma_C$ by the following linear functional on fine nodal values,
\begin{equation}\label{eq:20}
 \int f\dd\sigma_C=b(C)f(z_0)+\sum_{r,z}\frac{f(z)-I_{2r} f(z)}{r}\,\widehat c_{C,r,z}.
\end{equation}
Constants give the claimed mass. For a $1$-Lipschitz $f$, the multipliers have absolute value at most
$2\sqrt d$ and $\|f-I_q f\|_\infty\le\sqrt d\,q$. Use $\|\beta_C(X)\|_{\mathrm{TV}}\le k_C$ and \eqref{eq:4}.
\end{proof}

An arc contributes at most twice per level and only upon separation. Hence
\begin{equation}\label{eq:21}
 \E\sum_C qk_C\le\sum_s\frac{2s}{m^2}\sum_{e\in X}\min(1,\ell_e/s)\le 2LW/m^2,
\end{equation}
where $q$ is local to each box.

\subsection{An entropy bound for truncated displacements}\label{subsec:6.2}
On the fixed, unshifted half-open dyadic grid let $P_t$ average over side-$t$ cubes with respect to $\mu$,
with zero on empty cubes. Define
\begin{equation}\label{eq:22}
 f_t(x)=\frac{1}{\mu(x)}\sum_{\substack{e=uv\in X\\\ell_e\le t}}\theta_{e,x}(v-u),
 \qquad A_t=P_t f_t.
\end{equation}
Use Euclidean pointwise norms and $L^1(\mu)$ norms for fields. For $t\ge 1$, $j\ge 0$ define
\[
 H_{t,j}=(P_{2^{-j}t}-P_{2^{1-j}t})f_t,\qquad D_t=A_t-A_{2t}.
\]
Changing the truncation costs $\sum_{1\le t\le M}\|f_t-f_{2t}\|_1\le W$ since the length intervals are disjoint.

\begin{lemma}[Entropy estimate]\label{thm:12}
Uniformly for every integer $j\ge 0$,
\begin{equation}\label{eq:23}
 \sum_{1\le t\le M}\bigl(\|H_{t,j}\|_1+\|D_t\|_1\bigr)\lesssim_d W\sqrt{L\Lambda}.
\end{equation}
\end{lemma}
\begin{proof}
Split every displacement \emph{before summation} into its positive and negative parts in each
coordinate. Each of the resulting $2d$ nonnegative scalar fields $g_t$ is nondecreasing in $t$, is at most
$K'$ by \eqref{eq:15}, and has mass at most $W$. Fix $j$, put $Q_t=P_{2^{-j}t}$, and set
\[
 \phi(x)=x\ln(x/K')-x\quad(x>0),\qquad \phi(0)=0,\qquad
 a_t=\int\phi(Q_t g_t)\dd\mu.
\]
The function is convex and decreasing on $[0,K']$. Put $U=Q_t g_t$ and $V=Q_{2t}g_t$. The parent
average of $U$ is $V$. Since $g_t\le g_{2t}$,
\begin{align*}
 a_t-a_{2t}&\ge\int(\phi(U)-\phi(V))\dd\mu\\
 &\ge\frac12\int\frac{(U-V)^2}{U+V}\dd\mu
 \;\ge\;\frac{\|U-V\|_1^2}{4W}.
\end{align*}
For the second line subtract $\phi'(V)(U-V)$ on each parent of positive average. Its integral vanishes,
and $\phi''(x)=1/x$ gives the inequality by Taylor's formula and continuity at zero. A parent with
$V=0$ contributes zero. The last inequality is Cauchy--Schwarz.

Sum over $t$. Since $a_1\le 0$, Jensen's inequality with $w=\int g_{2M}\dd\mu$ gives
\[
 \sum_t\|(Q_t-Q_{2t})g_t\|_1^2\le-4Wa_{2M}
 \le 4Ww\ln(eK'\mu(P)/w)\le 4W^2\Lambda.
\]
Use continuity when $w=0$ and monotonicity of $x\ln(eK'\mu(P)/x)$ up to $K'\mu(P)$. Cauchy--Schwarz
over the scales and summation over the scalar fields prove the bound for $H$. Finally $D_t=
H_{t,0}+P_{2t}(f_t-f_{2t})$. Averaging contracts the $L^1$ norm.
\end{proof}

The monotonicity here is essential to the telescoping argument. Taking positive parts after
summing signed vectors would lose it.

\subsection{Prediction on one mesh}\label{subsec:6.3}
For $r\ge 1$ put $a=\max(r,h)$ and predict
\begin{equation}\label{eq:24}
 \widetilde c_{C,r,z}=\sum_{x\in P\cap C}b(x)\psi_{C,r,z}(x)
       +\int g_{C,r,z}\cdot A_a\dd\mu.
\end{equation}
For $r<1$ predict zero. Temporarily suppose the averages are known. For fixed $x,y$ with
$\|x-y\|_\infty\le u$, $u\ge 1$, and $1\le r\le s$, we have
\begin{align}
 \E\sum_{C\in\Q_s,z}\|g_{C,r,z}(x)\|_2&\lesssim_d r/s,\label{eq:25}\\
 \E\sum_{C\in\Q_s,z}\|g_{C,r,z}(x)-g_{C,r,z}(y)\|_2&
 \lesssim_d(r/s)\min(1,u/r).\label{eq:26}
\end{align}
Indeed, extend the shifted grid to all space. Only $O_d(1)$ gradients are active at any point, each of
norm at most $\sqrt d$, and the probability of being in the strip is $O_d(r/s)$. This also proves \eqref{eq:26} for
$u\ge r$. For $u<r$, variation within an element is $O_d(u/r)$, and requires proximity to the boundary.
A jump requires crossing a mesh plane while within $O(r)$ of a boundary. In different coordinate
directions the probabilities $O(u/r)$ and $O(r/s)$ multiply by independence. In the same direction
only constantly many mesh planes are relevant modulo $s$, giving $O(u/s)$. Counting half-integers in
intervals of length $u\ge 1$ includes all ties.

Write $E_{s,r}=\E\sum_{C\in\Q_s,z}|c_{C,r,z}-\widetilde c_{C,r,z}|$.

\begin{lemma}[Prediction error]\label{thm:13}
For $1\le r\le s$,
\begin{align}
 E_{s,r}&\lesssim_d\sum_{\ell_e\le r}\frac{\ell_e^2}{s}
   +r\sum_{\ell_e>r}\min(1,\ell_e/s)\notag\\
 &\quad+\frac{r}{s}\sum_{r<\ell_e\le a}\ell_e
   +\frac{r}{s}\sum_{j\ge1}\min(1,2^{1-j}a/r)\,\|H_{a,j}\|_1.\label{eq:27}
\end{align}
For $r<1$ the second term alone suffices.
\end{lemma}
\begin{proof}
First replace $A_a$ by $f_r$. Expanding $b=\dv X$, the endpoint contribution of $uv$ is $\one_{u\in C}\psi(u)-
\one_{v\in C}\psi(v)$. For $\ell_e\le r$ compare its assigned displacement term with
\[
 \int_0^1 g(u+\tau(v-u))\cdot(v-u)\dd\tau.
\]
Adding this integral to the endpoint contribution gives the desired signed exit value if exactly
one endpoint lies inside and zero for two inside. Integer endpoints prevent any arc from lying in
a half-integer mesh plane. An unwanted transit with both endpoints outside requires crossing
planes in at least two coordinates, since $\ell_e\le s$. Its probability is $O_d((\ell_e/s)^2)$ by independence. At
most $d+1$ boxes are traversed in their interiors. The sum of the nodal functions at a boundary
point is $r$, so this error is $O_d(r\ell_e^2/s^2)$. For an assigned point $x$ the whole arc lies within $27\ell_e$ of $x$
in infinity norm. Integrate \eqref{eq:26} over $\tau$, multiply by $\ell_e$ and sum with weights $\theta_{e,x}$. The error is
$O_d((r/s)\ell_e\min(1,27\ell_e/r))=O_d(\ell_e^2/s)$.

For $\ell_e>r$ the expected endpoint terms cost $O_d(r^2/s)$ by strip probability, and the true exits
cost $O_d(r\min(1,\ell_e/s))$ by \eqref{eq:7}. The latter dominates. For $r<1$ only true exits remain. Changing
$f_r$ to $f_a$ now costs the third term of \eqref{eq:27} by \eqref{eq:25}.

Finally $f_a-A_a=\sum_{j\ge1}H_{a,j}$, a finite sum because unit cubes contain at most one integer site.
Each summand has integral zero on each fixed parent cube of side $u=2^{1-j}a$. Subtract $g(x_B)$ from
$g$ there, using an arbitrary terminal $x_B$ of the cube fixed before the shift. For $u<1$ the summand
vanishes. Otherwise \eqref{eq:26} gives the last term.
\end{proof}

\subsection{Summation across scales}\label{subsec:6.4}
Put $\omega_{s,r}=\min(1,(h/r)^2)$. We claim
\begin{equation}\label{eq:28}
 \sum_s\sum_{q\le r\le s}\omega_{s,r}E_{s,r}
       \lesssim_d\frac{W}{m}\bigl(\sqrt{L\Lambda}+\log(2m)\bigr).
\end{equation}
Fix $t=s/r\in\{1,2,4,\ldots,m^2\}$. For an arc of length $\ell$, the first two terms of \eqref{eq:27} summed over $s$
cost at most
\[
 \sum_{s\ge t\ell}\ell^2/s+\sum_{\ell\le s<t\ell}\ell/t+\sum_{s<\ell}s/t
   \le O(\ell(1+\log t)/t).
\]
The third term requires $m\ell\le s<t\ell$ and costs at most $O(\ell(1+\log^+(t/m))/t)$, where $\log^+x=
\max(0,\log x)$. For the last term $a=s/\min(t,m)$ takes distinct values, and $a/r=\max(1,t/m)$.
Apply Lemma~\ref{thm:12} for each $j$ and use $\sum_{j\ge1}\min(1,2^{1-j}a/r)\le 3+\log^+(t/m)$. Consequently
\[
 \sum_s E_{s,s/t}\lesssim_d\frac{W}{t}
       \left(1+\log t+(1+\log^+(t/m))\sqrt{L\Lambda}\right).
\]
At a dyadic factor $2^j$ on either side of $m$ the quantity $\omega_{s,s/t}/t$ is $2^{-j}/m$. Summing proves \eqref{eq:28}.

\section{Encoding and proof of the running time}\label{sec:7}

\subsection{Numbers to be encoded}\label{subsec:7.1}
Fix $C$ of side $s$. For $r\ge h$ store a rounded correction vector $V_{C,r}=(c_{C,r,z}-\widetilde c_{C,r,z})_{z\in\mathcal Z_{C,r}}$. At
smaller $r$ use no correction. To supply the predictions, for $\max(1,h)\le u\le s$ let $U_{C,s}=A_s$ and
$U_{C,u}=D_u$ if $u<s$. Then $A_a=\sum_{a\le u\le s}U_{C,u}$. Each summand is constant on each fixed side-$u$
cube $B$. Set
\begin{equation}\label{eq:29}
 \lambda_{C,u}(B)=\sum_{\max(q,1)\le r\le u}
   \mu\{x\in B\cap C:\dist_\infty(x,\partial C)\le r\}.
\end{equation}
The second family consists of the scalar entries of $Y_{C,u}=(\lambda_{C,u}(B)U_{C,u}(B))_B$, omitting zero weights.
The cubes and weights are known. Only $O_d((s/u)^{d-1})$ cubes intersect the strip of width $u$ since
there are constantly many normal positions and $O(s/u)$ positions per tangential direction.

For decoding, divide by positive weights, use zero on omitted cubes, add the decoded functions,
and apply \eqref{eq:24}. For $r<1$ start with zero. Add the decoded corrections where applicable and use
\eqref{eq:20}. Writing $|\cdot|_1$ for the sum of absolute scalar entries, the errors satisfy
\begin{align}
 \sum_{r,z}|c_{C,r,z}-\widehat c_{C,r,z}|
 &\le\sum_{r<h,z}|c_{C,r,z}-\widetilde c_{C,r,z}|
    +\sum_{r\ge h}|V_{C,r}-\widehat V_{C,r}|_1\notag\\
 &\quad+O_d(1)\sum_{u\ge\max(1,h)}|Y_{C,u}-\widehat Y_{C,u}|_1.\label{eq:30}
\end{align}
Indeed the sum of the gradient norms at any point is $O_d(1)$ and vanishes off the width-$r$ strip. A
change at scale $u$ affects a prediction only if $\max(r,h)\le u$. The sum in \eqref{eq:29} accounts for \emph{all} these
uses.

\subsection{Finite lists}\label{subsec:7.2}
Put $P_0=(100dnMm)^{20d}$ and $\xi=P_0^{-5}$. These deliberately loose bounds dominate the number
of vectors over all boxes of one shift, their dimensions and their $\ell_1$ norms. Indeed $|X|\le 4n^2$,
$1\le\mu(x)\le\mu(P)\le 2dMn^2$, $\|f_t\|_\infty\le 4dMn^2$, and the weights at a scale sum to at most $L\mu(P)$.
There are fewer than $(4M)^d$ boxes and at most $(1+2\log m)(1+m^2)^d$ tests per box.

At scale $u=2^j h$, using $u=r$ for a correction, let $v$ be the vector of dimension $D$. Use zero if
$D=0$ or $|v|_1<\xi$. Otherwise choose a power of two $Z$ in $[|v|_1,2|v|_1)$ and round toward zero in
units $4^{-j}Z/D$. Thus
\begin{equation}\label{eq:31}
 |\widehat v-v|_1\le 2\cdot 4^{-j}|v|_1+\xi.
\end{equation}
Enumerate zero and all powers of two between $\xi$ and $2P_0$, and for each power all integer vectors of
sum of absolute values at most $D4^j$. The number for each $Z$ is at most $2^D\binom{D+D4^j}{D}=2^{O((1+j)D)}$,
by signed compositions. Generate them recursively using the remaining budget. Each family has
$D=O_d((m/2^j)^{d-1})$. The number of bits needed to encode these integers is
\[
 O_d\left(\sum_{j=0}^{\log m}(1+j)(m/2^j)^{d-1}\right)=O_d(m^{d-1}).
\]
The scale guesses cost $O(\log(2m)\log\log P_0)=O_d(m^{d-1}+\log(nMm))$ bits by $2ab\le a^2+b^2$. This
proves \eqref{eq:17}. Evaluate \eqref{eq:20} on the nodal basis of the fine grid to obtain at most $O_d(m^{2(d-1)})$ masses.
Since the mesh ratios are dyadic and the weights are integers, the entries can be decoded in polynomial time using rational arithmetic. No consistency test with a putative tour is required.

\begin{proof}[Completion of the proof of Lemma~\ref{thm:10}]
Use \eqref{eq:31} on the true vectors for the fixed witness. The first
two terms of \eqref{eq:30} in expectation sum to at most twice the left side of \eqref{eq:28}, apart from additive
$\xi$ terms. For the third, a given terminal is in the width-$r$ strip with probability $O_d(r/s)$ and
$\sum_{r\le u}r\le 2u$. Independence of the fields from the shift gives
\[
 \E\sum_{C\in\Q_s}|Y_{C,u}|_1\lesssim_d\frac{u}{s}
 \begin{cases}
  \|D_u\|_1,&u<s,\\
  \|A_s\|_1,&u=s.
 \end{cases}
\]
For $u<s$ fix $j$ and sum over $s$ with $u=2^j s/m$. The resulting $u$ are distinct. By Lemma~\ref{thm:12} the
error is at most
\[
 O_d(1)\sum_{0\le j<\log m}4^{-j}\frac{2^j}{m}\sum_{1\le u\le M}\|D_u\|_1
   \lesssim_d W\sqrt{L\Lambda}/m.
\]
For $u=s$ the multiplier is $1/m^2$ and $\|A_s\|_1\le W$, giving $O_d(LW/m^2)$. The additive errors together
are bounded by $P_0^2\,\xi\le W/m^2$ for nonempty $X$. Apply \eqref{eq:19} and \eqref{eq:21}.
\end{proof}

\subsection{Putting the estimates together}\label{subsec:7.3}
\begin{proof}[Proof of Theorem~\ref{thm:1}]
Use $A,B$ of order $C_d/\eta$ and $K$ of order $C'_d\log(2/\eta)/\eta$, rounding $B$ up to a
power of two. Choose the constants so that the last term of \eqref{eq:12} is at most $\eta\opt$. Choose $m$ to
be the least power of two at least
\[
 C''_d\eta^{-1}\sqrt{L\log(2/\eta)}.
\]
Since $L\ge\log(2/\eta)$, the ratio $\log(2m)/m$ is $O_d(\eta)$ with arbitrarily small constant for sufficiently
large $C''_d$. Indeed $\log(2m)=O(\log(2C''_d)+\log(2/\eta)+\log L)$. The same holds for $\sqrt{L\Lambda}/m$ and
$L/m^2$. Thus the list term of \eqref{eq:12} is at most $\eta\opt$. All parameter choices use upper bounds,
independent of the unknown witness. For lightness one may use the computed ratio of spanner
length to $p$-MST weight, multiplying by $1+\eta$ to compare with $\opt$.

Construct $H,G,\mu$. For every shift construct $J$, the portals and the lists, then minimize \eqref{eq:9}.
Recover a tour at the least root value. The fixed flow of Lemma~\ref{thm:9} is a witness for the expectation
in Lemma~\ref{thm:8}. Thus some shift gives value at most $((1+\eta)^2+3\eta)\opt$. Undoing scaling and lifting
the order costs a ratio at most
\[
 ((1+\eta)^2+3\eta)(1+\eta)+\eta\le 1+\eps.
\]

By Lemma~\ref{thm:7}, $w=O_d(B^{d-1}+K^{d-1}+1)=O_d(m^{d-1})$. By \eqref{eq:10} and \eqref{eq:17}, the total running time over all shifts is $2^{O_d(m^{d-1})}\poly_d(n)$.
Each local transportation problem is a rational linear program. Every table value is a sum of polynomially many local optima and edge costs, so its encoding length remains polynomial even if we use the product of their denominators.
The final integral transport has positive mass at most $n+\sum_C|T_C|$, so its copies can be written out. This proves~\eqref{eq:2}.

To see the dependence on the dimension, put $a=\eps^{-1}\sqrt{\log(1/\eps)}$. In the plane, $2a\sqrt{\log n}\le a^2+\log n$ gives running time
$2^{O(a^2)}\poly(n)=(1/\eps)^{O(1/\eps^2)}\poly(n)$.
In three dimensions, the exponent in~\eqref{eq:2} is $O(a^2\log n)$, giving $n^{O((1/\eps^2)\log(1/\eps))}$.
\end{proof}

\section{Fixed transitions, colors and paths}\label{sec:8}

Each label $x$ has an entry state $a(x)$ and an exit state $b(x)$ in $[k]$. In this section $b(x)$ denotes
a state, and $b_i$ denotes a divergence. Require $b(x)=a(y)$ whenever $y$ follows $x$. The directed
multigraph on states with arcs $a(x)\to b(x)$ must be balanced and weakly connected after deleting
isolated states. This is also sufficient by the Euler circuit criterion.

\begin{theorem}[Fixed transitions]\label{thm:14}
For fixed $k$ Theorem~\ref{thm:1} holds for fixed transitions,
with constants depending also on $k$. This includes polychromatic tours repeating a given or
optimized cyclic permutation of $k$ equally frequent colors. For fixed transitions and $2\le k\le n$
an explicit bound is
\[
 2^{O_d\!\left(k\left((k/\eps)\sqrt{\log n\,\log(k/\eps)}\right)^{d-1}\right)}
 \poly_d(n).
\]
Thus the planar scheme is fixed-parameter tractable jointly in $k$ and $1/\eps$.
\end{theorem}

\begin{proof}
In layer $i$ take one copy of every incident label, with divergence $b_i(x)=\one_{b(x)=i}-\one_{a(x)=i}$. At
every label insert a mandatory zero-cost directed switch from its entry copy to its exit copy, a loop
when the states agree. Require combined weak connectivity. The switches balance the divergences,
so a directed Euler circuit exists. Read its switches and shortcut the intervening layer walks. The
resulting cycle visits each label once in admissible order. Conversely a feasible tour gives a directed
circuit of equal cost using the switches and one layer arc per step. The construction for an ordered
color class $i$ assigns transition $i-1\to i$ modulo $k$ to each of its labels.

Round once and use identical locations for the copies of a label. Let $Q$ be the optimum on
the rounded instance. In each layer use its own $G_i,H_i$ on the incident labels, and the common
dissection. A visit to all labels shortcut to those of a layer gives an MST bound $(1+\eta)Q$ in $p$.
Layers with at most one label need no geometric arcs. The sum of the costs of the routed optimal
steps is at most $(1+\eta)^2 Q$. The nonloop switches are vertex-disjoint, so extend them to a spanning
tree of the combined support. Its within-layer arcs form forests $T_{0,i}$. For $F_i$ use both directions
of $G_i$ and one minimum $\ell_1$ matching from positive to negative $b_i$. The optimal layer steps give a
competing flow, even with zero-demand labels, so $\ell(F_i)\le (2/\eta)^{O_d(1)}Q$. Lemma~\ref{thm:9} works for these
forests and gives $X_i$ with additional cost at most $\eta Q/k$ per layer by increasing $K_0$ by a factor $k$.
In particular $K'\le(2k/\eta)^{O_d(1)}$.

For clarity about small layer costs, let $W_i=\ell(X_i)$ and $W=\sum_i W_i=\Theta_d(Q)$, by recovery and
the cost bound. Omit empty flows. Jensen's inequality yields
\[
 \sum_i W_i\sqrt{\ln(eK'\mu_i(P_i)/W_i)}
 \le W\sqrt{\ln\left(eK'\sum_i\mu_i(P_i)/W\right)}
 \lesssim_d W\sqrt{\log(2k/\eta)},
\]
where $P_i$ is the layer's label set. Take $A,B$ of order $k/\eta$, $K$ of order $(k/\eta)\log(2k/\eta)$ and $m$ of
order $(k/\eta)\sqrt{L\log(2k/\eta)}$ with sufficiently large dimensional constants. The sums of the patching
and list errors are each at most $\eta Q$ by the preceding estimates. If a layer has zero demand include
the zero entry explicitly. A singleton layer is interpreted directly.

Keep separate measures, active portals, and $J$ names in every layer, but a single partition
and distinguished name. Insert the switch at the leaf of its label by joining the relevant names.
Sum local transportation costs by layer. At the root solve one integral residual problem per layer.
The switch and forest connections suffice before the residuals are added, by the designated-forest
form of Lemma~\ref{thm:8}. Linearity of expectation gives the same ratio as before. Widths add and list
sizes multiply. The amplitude guesses in the encoding use $O_d(k\log(2m)\log\log P_0)=O_d(km^{d-1})$
bits since $m\ge\sqrt L$ and $\log P_0=O_d(L+\log m)$. This gives the displayed complexity. For an
unknown cyclic permutation try at most $(k-1)!$ orders and compare root values. For $1/\eps>n$
order enumeration alone suffices.
\end{proof}

\begin{corollary}[Open paths]\label{thm:15}
The same fixed-state bounds hold for paths with fixed endpoints
$s,t$ and for free endpoints. This includes alternating paths when the two class sizes differ by one.
\end{corollary}

\begin{proof}
For distinct $s,t$ introduce a fresh state, replacing $a(s)$ and $b(t)$ by this state. Its unique
layer step $t\to s$ is mandatory and free. Omit that layer's geometric optimization and represent
the connection by a fixed identification for connectivity only, using at most one extra straddling
name. The free arc and the two incident switches form a path and can be included in the initial
spanning tree. All other MST and matching bounds follow by shortcutting the open path. The
Euler circuit uses the free step between the two endpoint switches. Delete it and try all ordered
endpoint pairs when necessary. The one-label case is immediate.
\end{proof}

\section{A separate scheme for flexible transitions}\label{sec:9}

Now a label $x$ comes with a set $\A_x\subseteq[k]^2$. The algorithm chooses one transition per label and a
compatible cyclic order jointly. The layer divergences are unknown until those choices are made.

\begin{theorem}[Flexible transitions]\label{thm:16}
In fixed dimension $d\ge 2$ a deterministic algorithm detects
infeasibility or obtains a $(1+\eps)$-approximation in time
\[
 2^{O_d(k(\log n/\eps)^{d-1})}.
\]
In particular the planar running time is $n^{O(k/\eps)}$.
\end{theorem}

\begin{proof}
Use the preprocessing and shifted dissection of Section~\ref{sec:3}. For $1/\eps>n$ enumerate label
orders, testing compatibility along each order by composing the Boolean transition relations and
checking for a diagonal entry. The same test over all orders would be costly for $D=0$, so in that
case use arbitrary distinct artificial positions for the algorithm and keep any feasible order. Trim
the root to the least common ancestor of all occupied leaves. Below this root every box has a
terminal outside.

Use a separate complete bidirected module in each layer. Guess the chosen transition at each
occupied leaf, insert its switch, and introduce just the incident terminal copies. Each nonroot box
of side $s$ has a regular boundary grid with $p_0=\Theta_d(L/\eta)$ intervals per coordinate and $q_0=\Theta_d(p_0^{d-1})$
portals per layer. Order the portals by first visits in a depth-first traversal of a boundary grid
spanning tree. The sum of consecutive distances is $O_d(q_0s/p_0)$ by shortcutting. In the plane use
the cyclic order cut at a corner.

For an optimal feasible tour, decompose each layer step on its endpoint chains and move all
exits to closest portals. If $K_{C,i}$ counts steps in layer $i$ with exactly one endpoint in $C$, the expected
total additional cost is at most
\[
 O_d(1)\E\sum_{C,i}s(C)K_{C,i}/p_0\ \lesssim_d\ L\opt/p_0
\]
by~\eqref{eq:7}. Here $\opt$ is the rounded flexible optimum. Trimming can only decrease this bound.

At a boundary in one layer let $a_j$ be the net outward flow at portal $j$. The subtree has
divergence $-a_j$ there and its parent module contributes $a_j$. Write $K_1=K_{C,i}$, so $\sum_j|a_j|\le K_1$.
If $K_1<q_0$ retain the vector. Otherwise put $u=\lceil K_1/q_0\rceil$, $F_j=\sum_{\ell\le j}a_\ell$ and round each interior
prefix to a nearest multiple $F'_j$ of $u$, keeping both endpoint prefixes exact. Put $a'_j=F'_j-F'_{j-1}$.
Add signed flow $F_j-F'_j$ from portal $j$ to $j+1$ in the subtree's top module and the reverse in the
parent, interpreting negative amounts by reversal. The change at $j$ is $a_j-a'_j$ on the subtree side.
Add the full portal path in both directions in both modules. This connects every new portal to a
previously used one because $K_1>0$. All additions together cost $O_d(uq_0s/p_0)=O_d(K_1s/p_0)$. No
earlier connection is lost.

For each layer guess $K_1\in[0,n]$ and the integral boundary total in $[-n,n]$. After rounding, the
first $q_0-1$ entries in units of $u$ have sum of absolute values at most $K_1/u+q_0\le 2q_0$. The last
entry follows from the total. The small case needs no scaling. Signed compositions and an active
subset containing all nonzero entries give $n^{O(1)}2^{O(q_0)}$ choices per layer. A used zero-net portal may
be isolated on one side.

Use one partition on the union of active portals. In each layer impose local divergence equal
to the child boundary vectors, minus the current boundary vector, and the terminal demand
if present. Reject a nonzero total in any layer. Use the local arc and partition calculation of
Section~\ref{subsec:3.3} with the switch connections inserted at leaves. The local residual demands are now
integral and supported on actual module vertices. Complete them by integral transportation \emph{within}
each module. Forests of the rounded witness certify its connections, and any extra connections
made by the residual plans are harmless. Below the root every component must meet an active
exterior portal. An empty subtree has the empty state. At the root require one component. The
same cut-row argument preserves a least-cost connected completion. At an intermediate empty
vertex set use only the empty partition.

The reconstructed graph has balanced vertices and one switch per label. Euler recovery proves
feasibility and the length bound. Conversely any feasible order supplies the rounded witness, so
absence of a root solution certifies infeasibility. The number of simultaneous vertices is $O_d(kq_0)$,
and $n^{O(k)}$ is absorbed in $2^{O_d(kq_0)}$. Choose the constant in $p_0$ so the expected additive cost is at
most $\eta\opt$, enumerate shifts and lift as before.
\end{proof}

\paragraph{Successor restrictions.}
Suppose the allowed ordered pairs of consecutive labels are given as
$\bigcup_{i=1}^k U_i\times V_i$. Set $\A_x=\{(i,j):x\in V_i,\ x\in U_j\}$. A transition choice witnesses one rectangle for
each step and conversely. This covers any given directed adjacency rule on a fixed palette
by one rectangle per source color. Forbidding equal adjacent colors among $c$ colors uses $2\lceil\log c\rceil$
rectangles, one per bit and direction of disagreement. For $c$ unbounded this gives a planar QPTAS.
For two colors it gives the independent $n^{O(1/\eps)}$ planar scheme without reference measures or
spanners.

\section{Red and blue neighborhoods}\label{sec:10}
For ordinary Euclidean TSPN in the plane, Mata and Mitchell~\cite{mm} gave an $O(\log n)$-approximation for $n$ connected regions. Mitchell~\cite{mitdisj} obtained a constant-factor approximation when the regions are pairwise disjoint. Dumitrescu and T\'oth~\cite{dt} gave a constant-factor approximation for disks of arbitrary radii and ply via a reduction to a minimum-weight geometric hitting set problem. Bandyapadhyay et al.~\cite{bcllsx} gave PTASes for unit disks and for unit squares, allowing arbitrary overlap in both cases.

Alternation changes the cost of serving overlapping neighborhoods. Consider two unit disks at distance $\delta>0$, with $k$ red copies of one and $k$ blue copies of the other. The ordinary optimum is $2\delta$. Every alternating tour crosses the gap $2k$ times. Visiting a closest pair of points, one in each disk, alternately gives a tour of length $2k\delta$, which is optimal.

A label $i$ now specifies a nonempty compact planar set $P_i$ and a color. Choose one \emph{service point}
$x_i\in P_i$ and an alternating cyclic permutation of all labels, minimizing the length of the resulting
polygonal cycle. A visit is a designated service. As Figure~\ref{fig:4}(a) illustrates, a tour may pass
through a neighborhood without serving it. Several services may coincide and remain distinct in the order. There
are equally many labels of each color. Write $Q$ for the optimum and $d_i$ for the diameter of $P_i$. We allow polygons with rational vertices, disks with rational centers and radii, and finite sets of rational points. Packing conditions below concern the union of the two color classes.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,
    region/.style={draw=#1!80!white,fill=#1!7,line width=.64pt},
    candidate/.style={circle,inner sep=0pt,minimum size=5pt,
                      draw=#1,fill=white,line width=.75pt},
    tour/.style={draw=accentarc,line width=1.1pt,line join=round},
    direction/.style={decoration={markings,
      mark=at position #1 with {\arrow{Stealth[length=2.1mm,width=1.65mm]}}},
      postaction={decorate}}]
  \foreach \x/\y/\r in {.53/2.92/.54,3.20/2.16/1.145,6.50/1.08/.50}
    \draw[region=warm] (\x,\y) circle[radius=\r cm];
  \foreach \x/\y/\r in {5.80/2.84/.71,4.91/.32/.57,1.18/.47/.68}
    \draw[region=cool] (\x,\y) circle[radius=\r cm];
  \coordinate (a) at (.65,2.86);
  \coordinate (b) at (5.58,2.86);
  \coordinate (c) at (6.36,1.20);
  \coordinate (d) at (4.83,.53);
  \coordinate (e) at (3.05,1.46);
  \coordinate (f) at (1.41,.55);
  \draw[tour,direction=.83] (a)--(b);
  \draw[tour] (b)--(c)--(d);
  \draw[tour,direction=.49] (d)--(e);
  \draw[tour] (e)--(f)--(a);
  \foreach \v in {a,c,e} \node[redsite] at (\v) {};
  \foreach \v in {b,d,f} \node[bluesite] at (\v) {};
  \node at (2.64,2.32) {$P_i$};
  \node at (3.33,1.80) {$x_i$};
  \node at (5.97,3.16) {$P_j$};
  \node at (3.50,-.63) {(a) An alternating tour};
  \begin{scope}[shift={(5.89,-1.24)},scale=1.35]
    \fill[boxline!7] (1.56,.735) rectangle (6.94,2.48);
    \draw[region=warm] (3.20,2.16) circle[radius=1.145cm];
    \draw[region=cool] (5.80,2.84) circle[radius=.71cm];
    \draw[boxline!85!black,line width=.83pt] (1.56,2.48)--(6.94,2.48);
    \node at (1.79,2.72) {$\partial C$};
    \node at (1.97,1.13) {$C$};
    \node at (2.25,3.14) {$P_i$};
    \node at (4.99,3.33) {$P_j$};
    \foreach \x/\y in {2.48/2.21,2.94/2.76,3.55/2.98,4.00/2.18,3.64/1.73,3.23/2.05}
      \node[candidate=warm] at (\x,\y) {};
    \foreach \x/\y in {5.73/2.30,6.11/2.36,6.20/2.84,5.89/3.24}
      \node[candidate=cool] at (\x,\y) {};
    \node[redsite] at (3.05,1.46) {};
    \node[bluesite] at (5.58,2.86) {};
  \end{scope}
  \node at (11.63,-.63) {(b) Two straddling labels};
\end{tikzpicture}
\caption{(a) The upper edge crosses $P_i$, but the tour serves $P_i$ only at $x_i$.
(b) Both candidate sets straddle $C$. Of the two selected candidates (filled dots), only the red one lies in $C$.}
\label{fig:4}
\end{figure}

\subsection{Which meaning of nearly disjoint?}\label{subsec:10.1}
For ordinary TSPN, Dumitrescu and Mitchell \cite[Corollary~1]{dmn} consider disks of bounded radius
ratio which become disjoint under a common constant-factor concentric shrinkage. A useful
formulation with several scales is the weak disjointness condition of \cite[Definition~2.1]{cj}. A group
has a scale $\rho>0$ and points $z_i\in P_i$ at mutual distances at least $\rho$, with $P_i\subset B(z_i,\alpha\rho)$. Different
groups can have arbitrarily different scales. Here and below $B(z,r)$ is a closed disk.

We use two packing conditions. Constants in the bounds may depend on the indicated geometric
constants.
\begin{itemize}
\item[(P)] Each disk of radius $r>0$ meets at most $c$ regions of diameter in $[r,2r)$.
\item[(D)] Each disk of radius $r>0$ meets at most $c$ regions of diameter at least $r$.
\end{itemize}
Condition (D) implies (P). Write \emph{ply} for the maximum number of regions containing a point. An
almost-everywhere bound suffices for area arguments. Global fatness means $|P_i|\ge a d_i^2$, where $|P_i|$
is area and $a>0$ is fixed. With bounded ply it gives (P) by summing areas in a concentric disk of
radius $3r$. The same proof works with disjoint inscribed disks of radii at least $ad_i$. Local fatness
requires
\[
  |P_i\cap B(x,r)|\ge ar^2\qquad (x\in P_i,\ 0<r\le d_i).
\]
With bounded ply this gives (D), by summing inside the disk of radius $2r$. For convex globally fat
sets, homothety about $x$ by $r/d_i$ proves local fatness.

\begin{theorem}[Alternating TSPN in the plane]\label{thm:17}
The following deterministic guarantees hold.
\begin{enumerate}
\item For a fixed number of weakly disjoint groups with fixed $\alpha$ there is an EPTAS with running
time $2^{(1/\eps)^{O(1)}}\poly(n)$. This also holds under (P) for a bounded number of
occupied dyadic diameter classes. In particular it covers nearly disjoint disks of comparable
radii, and comparable globally fat regions of bounded ply. Arbitrary additional point labels are
allowed.
\item Under (D), including bounded-ply disks of arbitrary radii, there is a $(1+\eps)$-approximation in
time
\[
  2^{O(\eps^{-1}\log^2(n/\eps))}.
\]
The same bound holds under (P) with $O(\log n)$ occupied dyadic classes of positive diameters,
including polynomial diameter ratio.
\end{enumerate}
\end{theorem}

In contrast, Theorem~\ref{thm:21} below gives APX-hardness for globally fat simple polygons of ply two,
even with disjoint large inscribed disks. The distinction between (P) and (D) matters when sizes
are unrestricted. We first give an elementary scheme that proves part~2 and a PTAS in part~1.
We then improve the latter to an EPTAS. Theorem~\ref{thm:20} sharpens the exponent in part~2 to order
$\log^{3/2} n$ at fixed accuracy.

\subsection{Discretization and packing}\label{subsec:10.2}
Fix a sufficiently small $\eta=\Theta(\eps)$, and let $L_*=\lceil\log_2(2n/\eta)\rceil$. We can detect $Q=0$ by testing
common intersection. Otherwise try dyadic guesses $U$, one of which satisfies $Q\le U<2Q$. Here
are details to allow very large input coordinates and tangencies. Let $u$ be the minimum side
of an axis-parallel square meeting every region. Then $u\le Q\le\sqrt{2}\,nu$. Square feasibility is a
Boolean combination of polynomially many bounded-degree sign conditions in the two translation
coordinates and the side. For polygons use a triangulation and the separating axes of a triangle
and a square. For disks use the squared distance from the center to the square. Fixed-dimensional
real algebraic decomposition \cite{bpr} detects zero and isolates the positive minimum. For $u>0$, standard root bounds imply that $|\log u|$ is polynomial in the input size. Thus polynomially many dyadic guesses suffice.

For each guess use a square of side $U$ divided into $\lceil 100n/\eta\rceil$ intervals on each axis, with mesh $\delta$.
Enumerate translations realizing every pattern of incidences between closed grid cells and regions.
In translation space use the same sign conditions for each cell, and sample all faces, including
edges and vertices. This takes time polynomial in $n$ and $1/\eta$. Discard a pattern missing a label. For
each incidence keep a feasible point for lifting and use the cell center as its proxy, translated back
to a common origin. Offset the proxy of label $i$ horizontally by $i\delta/(10n)$. For $d_i<\delta$ retain only
one proxy. All proxies are distinct on an integer grid after scaling by $10n/\delta$, of polynomial side in
$n,1/\eta$. Algebraic witnesses for lifting can be obtained by projection onto a cell for a disk and by
clipping triangles for a polygon.

For a translation pattern of an optimum, the proxies simulate its contacts up to a common
translation and $O(\delta)$ per point. This holds even if the sampled translation differs from the original
one. Conversely every proxy choice lifts with the same error. The changes in tour length are $O(n\delta)$
since a moved contact has two incident edges. Use the rational norm of \eqref{eq:6} on proxies. Across
guesses minimize the unscaled certified cost plus a uniform lifting allowance, say $10n\delta$ for that
guess. Only the guess and pattern corresponding to an optimum need a comparison bound.

Let $C_i$ denote the candidate set of label $i$, and let $D_i$ be its $\ell_1$ diameter in unscaled units. We
allow further deletion of candidates, retaining at least one per label. With $F_*=1$ in part~1 and
$F_*=L_*$ in part~2 we have, for the good guess and pattern,
\begin{equation}\label{eq:32}
  \sum_i D_i=O(F_*Q),\qquad
  \#\{i:C_i\text{ straddles } C,\ D_i\ge s/A\}=O(A+F_*)
\end{equation}
for every dissection square $C$ of side $s$ and $A\ge 2$. Straddling means having candidates inside
and outside. Constants can be chosen from the packing bounds. For other guesses one may skip
dissections exceeding the stated width budgets.

To see the first bound, $D_i=O(\min(d_i,U))$ for nonsingletons. A length-$Q$ curve is covered
by $O(1+Q/r)$ disks of radius $r$ by sampling in arc length. Under (P) the class $[r,2r)$ therefore
contributes $O(Q)$ for $r\le U$. Between $\delta$ and $U$ there are $O(L_*)$ classes. Under (D) only $O(1)$
regions of diameter at least $U$ meet the tour. Under (P) alone use the assumed class count above
$U$ as well. For a weakly disjoint group use disks of radius $\rho$ in the cover. Each meets $O_\alpha(1)$ regions
by center separation and every diameter is at most $2\alpha\rho$. This proves the bound for a fixed number
of groups, as in \cite[Lemma~2.1 and Corollary~2.1]{cj}.

For the second bound suppose first that $\delta\le r\le s$. A straddler of diameter in $[r,2r)$ has an
actual incidence within $O(r)$ of the square boundary, in the sampled translation. Indeed its inside
and outside proxies are within $O(r)$ of each other. Cover that strip by $O(1+s/r)$ disks of radius
$r$. Summing from $r=\Omega(s/A)$ to $s$ costs $O(A)$ under (P). Larger regions meet a disk of radius
$O(\max(s,\delta))$ and have diameter at least $\max(s,\delta)$, up to fixed factors. Use a constant-size cover
at that scale and (D), or (P) per remaining class. For a weakly disjoint group the same boundary
cover at scale $\rho$ gives $O_\alpha(1+s/\rho)$, since $\delta\le d_i\le 2\alpha\rho$ and $\rho=\Omega_\alpha(s/A)$ for a counted label. This
also shows directly that the estimates require no knowledge of the group partition.

\subsection{A direct scheme with one bit per straddling label}\label{subsec:10.3}
Fix a default $q_i\in C_i$ before the shift. Call a nonsingleton label \emph{bad} if the least common ancestor
of all its candidates has side greater than $AD_i$, with both quantities in the same units. It is then
restricted to $q_i$. At the largest dyadic side at most $AD_i$, separation requires a grid line to cut the
candidates' bounding rectangle. The two coordinate spans sum to at most $2D_i$, so
\begin{equation}\label{eq:33}
  \Pr[i\text{ bad}]\le 4/A,\qquad
  \E\sum_{i\text{ bad}} D_i=O(F_*Q/A).
\end{equation}
As in \eqref{eq:11} the event is empty above the root. Every surviving straddler at side $s$ has $D_i\ge s/A$.
Take $A$ of order $F_*/\eta$ with a sufficiently large constant.

Use the two transitions $(1,2)$ for red and $(2,1)$ for blue in Section~\ref{sec:9}. Each candidate leaf
may be unused or carry the switch for its label. For each straddling label store a bit indicating
whether its selected candidate lies in the box $C$. In Figure~\ref{fig:4}(b), the bit is $1$ for $i$ and $0$ for $j$.
For labels with no candidate in the box the value is zero, and for those
with all candidates in it the required value is one. At each merge add the four child values for each
label, reject sums above one, and enforce the parent values. The root therefore selects exactly one
candidate of each label. To use the trimmed-root rule, enumerate the least common ancestor of
the selected leaves and a selected candidate in each of two distinct children of that ancestor. Force
these choices and remove exterior candidates, rejecting a missing label. These deletions can only
reduce the set of straddlers. The two guesses ensure a service outside every proper descendant.
The remaining flow and connectivity rules apply verbatim, with an empty option at a candidate
leaf.

One needs care with the expected snapping cost. Fix a nearly optimal proxy tour before the
shift and write $x_i$ for its contacts. Use the same order with $x_i$ changed to $q_i$ for bad labels. Its
expected increase is at most twice the second quantity in \eqref{eq:33}. This changed tour depends on the
shift. For each successive pair $i,j$, bound its nonnegative snapping charge by the sum for the four
\emph{fixed} pairs in $\{x_i,q_i\}\times\{x_j,q_j\}$. The total $\ell_1$ length of all these pairs is $O(Q+\sum_i D_i)$. By \eqref{eq:7} and
the prefix rounding proof of Theorem~\ref{thm:16}, the expected snapping and rounding cost with $p_0$ portal
intervals is
\[
 O\left(\frac{L_*}{p_0}\left(Q+\sum_i D_i\right)\right).
\]
Use $p_0=\lceil CF_*L_*/\eta\rceil$ with a sufficiently large constant $C$. Enumerating shifts, the two root
witnesses and all translation patterns now gives error $O(\eta Q)$ including discretization. The time is
\[
  2^{O(p_0+A+F_*)}\poly(n,1/\eta)
  = 2^{O(F_*L_*/\eta)}.
\]
This proves part~2 of Theorem~\ref{thm:17} and gives an independent PTAS for part~1. The factor $F_*$ in the
portal bound is precisely where this proof loses polynomial time for arbitrary disk radii.

\subsection{An EPTAS when the truncated diameter sum is bounded}\label{subsec:10.4}
We prove part~1 using the boundary lists of Lemma~\ref{thm:10}. The issue is that the divergence at each
candidate is unknown. We temporarily move every demand to its default, predict the resulting
flow, then subtract the moves of unforced labels \emph{exactly}.

\paragraph{Reduction of the candidate sets.}
Now $\sum_i D_i=O(Q)$. For each nonsingleton keep a maximal
$\eta D_i$-separated subset in $\ell_1$, using its diameter before deletion. It has $O(\eta^{-2})$ members by planar
packing. The additional tour cost is at most $2\eta\sum_i D_i=O(\eta Q)$. Recompute diameters and
choose defaults on the reduced sets before shifting. In the rest of this proof $P$ denotes all retained
candidates. Put $R_\eta=(2/\eta)^{O(1)}$, allowing the exponent to increase in successive bounds. The
lengths in this proof are expressed in the same units as $Q$, with the common grid scaling understood.
In applying the finite list bounds use the number of retained candidates in place of the original
point count and the enlarged polynomial grid bound. Their logarithms are $O(L_*)$.

The minimum spanning tree on $P$ costs at most $R_\eta Q$. Indeed, attach the alternatives of each
label by a star to a service point of a near-optimal proxy tour. Thus both spanners $G,H$ of
Section~\ref{sec:4}, built on $P$, have $\ell_1$ length at most $R_\eta Q$. The proxy optimum $Q'$ is between $Q-O(n\delta)$
and $Q+O(\eta Q)$ by lifting and the net argument.

\paragraph{A fixed reference before choosing services.}
Write $b_i=2$ on red labels and $b_i=-2$ on blue
ones. For analysis fix optimal proxy contacts $x_i$ and route the oriented tour on $G$, obtaining $X_0$
with $p(X_0)\le (1+\eta)^2Q'$. Protect one oriented copy on each edge of a spanning tree $T_0$ of its
support, including any intermediate candidates used. Form a multiset $V_i$ of two copies of $q_ix_i$
directed from $q_i$ to $x_i$ for red and in reverse for blue. Omit loops. Write $V=\bigcup_i V_i$. Then
\[
  Z_0=X_0+V,\qquad \dv Z_0=b_q:=\sum_i b_i\delta_{q_i},\qquad p(V)=O(Q).
\]
Build a known flow $F$ from twice a minimum $\ell_1$ red--blue matching of defaults, both directions
of $G$, and two copies in each direction between each default and each of its other candidates. Its
divergence is $b_q$, and both $F$ and $Z_0$ contain $T_0+V$, counting multiplicities. The default matching
is bounded by reading alternate edges after moving the proxy tour to defaults, so $\ell(F)\le R_\eta Q$.

Run the proof of Lemma~\ref{thm:9} on $Z_0,F$, subtracting the common multiset $T_0+V$ in place of the
tree. Its only uses are cancellation in the circulation and charging the restored copies to $F$. With
$\mu$ defined by \eqref{eq:14} and $K_0$ a sufficiently large polynomial in $1/\eta$, \eqref{eq:16} gives a fixed $Z$ with
\[
  T_0+V\le Z,\qquad \dv Z=b_q,\qquad p(Z)\le p(X_0)+p(V)+\eta Q.
\]
The assignment bound holds with $K'\le R_\eta$. Also $\ell(Z)=O(Q)$ and $\ell(Z)=\Omega(Q)$, since $Z-V$
has the true service divergences and contains $T_0$. Its other components are balanced and can
be dropped before applying Lemma~\ref{thm:4}. Thus $\Lambda=O(\log(2/\eta))$. Use Lemma~\ref{thm:10} for $Z$ with $m$ a
sufficiently large dyadic multiple, up to rounding, of $\eta^{-1}\sqrt{L_*\log(2/\eta)}$. The expected sum of list
errors is $O(\eta Q)$. All lists are computed from $P,b_q,\mu$, independent of the unknown $x_i$.

\paragraph{Changing the required divergence after the shift.}
For each shift use \eqref{eq:33}. Put $V_g=\bigcup_{i\text{ good}}V_i$ and $V_b=V-V_g$. Our comparison flow is
\[
  Y=Z-V_g,\qquad \dv Y=\sum_{i\text{ good}} b_i\delta_{x_i}+\sum_{i\text{ bad}} b_i\delta_{q_i},
  \qquad p(Y)\le p(X_0)+\eta Q+p(V_b).
\]
In particular $\E p(V_b)=O(Q/A)$. For each good straddler store its chosen candidate identity. Use
the preceding selection rule, checking also that the identity agrees wherever passed down and that
the selected leaf is exactly that candidate. More explicitly, at the first split of a full candidate set
choose one identity, and at every subsequent split pass it to every child that contains some of the
set, even if the identity lies elsewhere. A label with just one retained candidate has a forced choice.
Replace each list entry by
\begin{equation}\label{eq:34}
  \sigma_C-\beta_C(V_g).
\end{equation}
An arc with both ends inside or both ends outside contributes zero, so the stored identities suffice.
The new total is the selected divergence in $C$ and the error against $\beta_C(Y)$ is identical to the old
error against $\beta_C(Z)$, for every shift. This identity is why a shift-dependent selection causes no
independence problem here.

\paragraph{Connectivity with optional candidates.}
Build $J$ as in Lemma~\ref{thm:7} from the exceptional edges of
$H$ and, in addition, the full stars at the defaults of bad labels, in both directions. Use one common
tiling for all marks. The expected cost of the added stars is at most $R_\eta Q/A$. In the tile calculation
use as the fixed set of possible edges all of $H$ and all default stars, of length at most $R_\eta Q$. The
branch-count argument there applies to every selected subset. Thus $\E p(J)\le R_\eta Q(1/A+1/B)$
and the number of crossing component names is $O(B)$.

It suffices to certify the connections of $T_0$. This tree is fixed before the shift and still present in
$Y$. Use the snapping and replacement paths of Lemma~\ref{thm:8} on its copies alone. Leave every other arc
of $Y$ exact for local transportation. Each bad default is connected to its former service by $J$. The
total expected additional cost, including the change of boundary measures from snapping, is
\[
 O(R_\eta(1/A+1/B)+\log(2A)/K)Q.
\]
Take $A,B,K$ sufficiently large polynomials in $1/\eta$, with $B$ dyadic. The display is $O(\eta Q)$.

For clarity, the following modification of Section~\ref{subsec:3.3} allows unused candidates. Include isolated
candidates in $J$ and charge its full cost. Guess one selected service of a fixed label and keep its
component name $o$ permanently. Activate a name if a candidate in it is selected or used as an
auxiliary endpoint of a certificate arc. At a leaf one may guess such auxiliary use, requiring it if
an arc uses the candidate. Only selected leaves carry nonzero divergence. Store an active subset
of crossing names and a partition on the active bag, including $o$. At a merge take the union of
activations, identify equal names and reject every component lost on forgetting. A crossing name
need only be active on the side where it has been used. Any component of $J$ with uses on both
sides has a crossing name, so this checks exactly the required connections. At the root require one
block. Discard unused components of $J$ on recovery. The residual plan of Lemma~\ref{thm:6} has endpoints
only at selected services or certificate vertices after cancellation. Auxiliary vertices have zero
divergence, as required by Lemma~\ref{thm:4}.

The preceding witness therefore gives an expected value at most $Q'+O(\eta Q)$ by Lemma~\ref{thm:6}.
There are $O(A+1)$ straddler identities per box, each taking $O(\log(2/\eta))$ bits. The connectivity
width is $O(B+K+1)$, and \eqref{eq:34} leaves the list size unchanged for fixed identities. By \eqref{eq:10} and
\eqref{eq:17} the time, including all shifts, is bounded by
\[
  2^{(2/\eta)^{O(1)}+O(\eta^{-1}\sqrt{L_*\log(2/\eta)})}\poly(n)
  \ \le\ 2^{(2/\eta)^{O(1)}}\poly(n).
\]
Choosing the constant in $\eta=\Theta(\eps)$ sufficiently small proves part~1 of Theorem~\ref{thm:17}.

\subsection{Arbitrary radii with a separation margin}\label{subsec:10.5}
\begin{corollary}\label{thm:18}
Under (D) the EPTAS also applies if $\sum_i\min(d_i,Q)\le c'Q$ for a fixed $c'$. In
particular, disks of arbitrary radii admit an EPTAS if a concentric enlargement by a fixed factor
$1+\lambda>1$ leaves their interiors pairwise disjoint.
\end{corollary}
\begin{proof}
Condition (D) gives the second estimate of \eqref{eq:32} with $F_*=1$. The extra hypothesis gives
the first, since $U<2Q$. Those are the only geometric inputs to the EPTAS. For the disk claim, let
$r_i$ be the radius of disk $i$. Between successive services $i,j$ the tour pays at least $\lambda(r_i+r_j)$ by the
center distances. Summing yields $Q\ge\lambda\sum_i d_i$.
\end{proof}

\begin{corollary}[Few nearby regions of the opposite color]\label{thm:19}
Assume (D). If for fixed $c>0$ and
integer $k\ge 0$ each region $P_i$ of positive diameter has at most $k$ opposite-color regions at set-distance
at most $cd_i$, then there is an EPTAS. Neither comparable diameters nor positive separation is
required.
\end{corollary}
\begin{proof}
If there are at most $k$ labels per color, the truncated sum is at most $2kQ$. Otherwise
follow an optimal tour forward from each service $i$ for $2k+1$ edges. The $k+1$ opposite-color
labels encountered are distinct. At least one lies farther than $cd_i$ from $P_i$ for $d_i>0$. Thus this
subpath pays at least $cd_i$. Each edge is counted $2k+1$ times, giving $\sum_i d_i\le (2k+1)Q/c$. Apply
Corollary~\ref{thm:18}.
\end{proof}

\paragraph{The logarithmic loss in the packing bound can occur.}
For each reduced fraction $a/b$
with $1\le a\le b\le M$, use the disk tangent to the $x$-axis at $(a/b,0)$ from above, of radius $1/(4b^2)$.
Distinct fractions differ by at least $1/(bd)$ for denominators $b,d$. This exceeds twice the geometric
mean of the radii, so even the closed disks are disjoint. Delete at most one disk for parity and
color in alternating order along the axis. Walking the tangencies and returning to the first gives
$Q\le 2$. The disks at $1$ and $1/2$ have a constant positive gap, and we can retain both, so $Q=\Omega(1)$.

Each dyadic block $t/2<b\le t$ contributes $\Omega(1)$ to the diameter sum. Indeed the number of
noncoprime ordered pairs in $[1,t]^2\cap\Z^2$ is at most $t^2\sum_{j\ge 2}j^{-2}\le (1/4+1/9+1/3)t^2$ by the integral
test. At least half the remaining pairs have first coordinate no greater than the second. Removing
those with second coordinate at most $t/2$ loses at most $t^2/8+O(t)$ such pairs, leaving $\Omega(t^2)$. Thus
$\sum_i\min(d_i,Q)=\Omega(Q\log n)$. This is a limitation of the diameter argument. It gives no hardness
conclusion for disks.

\subsection{A sharper bound for many scales}\label{subsec:10.6}
We give a refinement of part~2 of Theorem~\ref{thm:17}. A useful sufficient condition for a PTAS is that
points close to two possible neighbors are localized. The number of possible neighbors may be
large.

\begin{theorem}\label{thm:20}
Under either hypothesis of part~2, the running time can be reduced to
\[
  2^{O(\eps^{-1}\log(1/\eps)\log^{3/2}(n/\eps))}.
\]
For $x\in P_i$ let $h_i(x)$ be the sum of its distances to the two nearest distinct opposite-color regions,
and put $S_i(t)=\{x\in P_i:h_i(x)\le t\}$. Assume (D) and suppose for fixed $c,C>0$ that
\begin{equation}\label{eq:35}
  \operatorname{diam}(S_i(t))^2\le C d_i t\qquad (0\le t\le cd_i)
\end{equation}
for all nonsingleton regions, taking the diameter of the empty set as zero. Then the exponent
improves to $O_{c,C}(\eps^{-1}\log(1/\eps)\log(n/\eps))$, giving a PTAS. Assume at least two labels per color in
this assertion.
\end{theorem}

\begin{proof}
Use the full discretization, with no net reduction. For every nonsingleton candidate set
choose a known weight $a_i\ge D_i$ comparable to $\min(d_i,U)$. For example take a constant times
the lesser of $U$ and the larger coordinate span of the region, rounded up on the integer grid.
For singletons put $a_i=0$ and omit them from weighted sums. The packing proof of \eqref{eq:32} gives
$M_1:=\sum_i a_i=O(L_* Q)$. The case $M_1=0$ is the point problem. Fix a proxy tour of length
$Q+O(\eta Q)$ before shifting and denote its contacts by $x_i$. We will use
\begin{equation}\label{eq:36}
  E_2=\sum_{a_i>0}\frac{\|x_i-q_i\|_1^2}{a_i}\le C_0 FQ.
\end{equation}
For arbitrary defaults this holds with $F=L_*$. We first show how to obtain time with exponent
$O(\eta^{-1}\log(2/\eta)L_*\sqrt{F})$ for any known bound $1\le F\le L_*$. The algorithm need not know the
contacts witnessing \eqref{eq:36}.

\paragraph{Predicting only the moves to defaults.}
Let $X$ be the physical oriented tour and use the
two-copy moves $V_i$ defined above. Now $Z=X+V$ without spanner routing. Its divergence is the
known $b_q$. Write $W_v=\ell(V)\le 2\sqrt{M_1E_2}$. Use the prediction \eqref{eq:24} with $b_q$ for the endpoint term
and \emph{only} $V$ in the displacement field \eqref{eq:22}. Assign each move entirely to $q_i$ with $\mu(q_i)=a_i$. No
mass is required elsewhere. The recipient is an endpoint, and the total squared $L^2(\mu)$ norm of the
final nonnegative coordinate fields, splitting signs as in Lemma~\ref{thm:12}, is at most $4E_2$.

For each such scalar field $g_t$ and each fixed $j\ge 0$ write $P'_t=P_{2^{-j}t}$. Orthogonality of averaging
on nested cubes gives
\[
  \left\|(P'_t-P'_{2t})g_t\right\|_2^2
   =\left\|P'_tg_t\right\|_2^2-\left\|P'_{2t}g_t\right\|_2^2.
\]
For the sum over scales use the following telescoping estimate. Regard $g_t$ as the sum of nonnegative
increments $e_u$ entering at dyadic times $u\le t$. For a pair of increments $e_u,e_v$, put $t_0=\max(u,v)$.
Its contribution to the sum of the squared differences is
\[
  \sum_{t_0\le t\le M}\bigl(\langle P'_t e_u,P'_t e_v\rangle-
  \langle P'_{2t}e_u,P'_{2t}e_v\rangle\bigr)
   \le \langle P'_{t_0}e_u,P'_{t_0}e_v\rangle.
\]
Summing first over the earlier increment bounds the result by $2\int g_\infty\sup_t P'_t g_\infty\,d\mu$, where $g_\infty$
contains all increments. This is at most $4\left\|g_\infty\right\|_2^2$ by the $L^2$ maximal inequality. For completeness,
maximal dyadic cubes of average greater than $y$ give $y\mu\{g^*>y\}\le\int_{\{g^*>y\}}g_\infty\,d\mu$ for $g^*=\sup_t P'_t g_\infty$.
Multiplying by two and integrating over $y>0$ gives $\|g^*\|_2^2\le 2\int g_\infty g^*\,d\mu$. Hence Cauchy--Schwarz
over space and scales and the change of truncation in \eqref{eq:22} yield, uniformly in $j$,
\begin{equation}\label{eq:37}
 \sum_t(\|H_{t,j}\|_1+\|D_t\|_1)=O(\sqrt{L_*M_1E_2}+W_v).
\end{equation}

The physical arcs omitted from the displacement term cost at most $O((r/s)\ell(X))$ in $E_{s,r}$ per
mesh. For a short arc of length $\ell\le r$ use the short-arc proof of Lemma~\ref{thm:13}, dropping the entire
assigned gradient term at an extra expected cost $O(r\ell/s)$ by \eqref{eq:25}. For a longer arc the bound
$O(r\min(1,\ell/s))$ suffices, also for $r<1$ in integer grid units. Summing with $\omega_{s,r}$ costs $O(L_*Q/m)$,
since $\sum_r\omega_{s,r}\,r/s=O(1/m)$ at each side.

All remaining estimates in \eqref{eq:28} and \eqref{eq:30} apply to the moves alone, with \eqref{eq:37} in place of
Lemma~\ref{thm:12}. The fine mesh term \eqref{eq:21} counts both kinds of arcs. Thus for $Z$ we obtain the expected
total list error
\begin{equation}\label{eq:38}
  O\left(\frac{L_*Q+\sqrt{L_*M_1E_2}+W_v\log(2m)}{m}
       + \frac{L_*(Q+W_v)}{m^2}\right).
\end{equation}
The finite encoding is unchanged. In grid units the positive weights are between one and a
polynomial in the grid side and the input count. Zero-weight sites are omitted from averages,
while the endpoint term uses all default locations. This gives the list size of \eqref{eq:17} with a
polynomial prefactor. Take $m$ dyadic of order $C_1\eta^{-1}\log(2/\eta)L_*\sqrt{F}$. Then \eqref{eq:38} is $O(\eta Q)$, since
$W_v=O(Q\sqrt{L_*F})$ and $\log(2m)=O(\log(2/\eta)+\log(2L_*))$.

\paragraph{Boundary correction without candidate identities.}
Use the same bad-label rule as in \eqref{eq:33},
and take $A,B,K$ all of order $C_2L_*/\eta$ with $B$ dyadic. The comparison flow is $Y=X+V_b=Z-V_g$.
This time keep only the selection bits. In \eqref{eq:34} replace $\beta_C(V_g)$ by a guessed signed integral vector at
the $O(m)$ regular boundary portals of mesh $s/m$. Require its total to be $b_q(C)$ minus the selected
divergence in $C$, known from the bits. Its absolute sum need only be twice the number of good
straddlers or less, hence $O(A+L_*)$ by \eqref{eq:32}. Signed compositions give $2^{O(m+A+L_*)}$ guesses. There
is no need to check that a guessed correction comes from specific arcs. The selected divergence
enforces the mass condition for recovery in Lemma~\ref{thm:6}.

For comparison, round the actual exits of $V_g$ to this mesh. A move of length $\ell_i=\|x_i-q_i\|_1>0$
is charged only at sides $s\le AD_i$. By \eqref{eq:7}, its expected charge over all sides, including both copies,
is at most
\[
  \frac{O(1)}m\sum_{s\le AD_i}s\min(1,\ell_i/s)
    \le \frac{O(1)}m\ell_i\bigl(1+\log(AD_i/\ell_i)\bigr).
\]
Since $x\log(1/x)$ is bounded on $[0,1]$, the sum is $O((W_v\log(2A)+M_1)/m)=O(\eta Q)$. Keeping the
ratio $D_i/\ell_i$ in this estimate matters when the quadratic bound is small.

\paragraph{Connecting a forced service.}
The candidate sets can now be large. For each nonsingleton
use just four potential links from its default to the corners of its candidates' bounding rectangle.
These are integer grid points. Suppress zero links and duplicate corners of a single rectangle. The
total potential length is $O(M_1)$. Put both directions of the links of bad labels into $J$, and group
the marks as in Lemma~\ref{thm:7}. The fixed set of potential links suffices for the tile calculation, so
$\E p(J)=O(M_1(1/A+1/B))=O(\eta Q)$ with $O(B)$ crossing names.

Route every arc of $X$ through the ordinary connectivity portals of mesh $s/K$. This costs an
expected $O(L_*Q/K)$ extra, including the change in the boundary measures, since $X$ is fixed. For
each bad label, the dyadic cell of side in $[D_i,2D_i)$ containing $x_i$ contains a corner of its bounding
rectangle. In each coordinate the interval spans at most two cells, so one extreme is in the same
cell as the contact. Combine the two extremes. Connect $x_i$ to this corner by a bidirectional portal
route. Its cost is deterministically $O(D_i)$ by geometric summation up to their common cell, hence
the expected sum is $O(M_1/A)$. Leave the arcs of $V_b$ exact for transportation. They cost $O(M_1/A)$
in expectation. The added bidirectional routes have zero local divergence.

The auxiliary-candidate rules above allow $x_i$ to be used even when $q_i$ is selected instead.
Coincident corners of different stars may be joined at the leaf by zero-cost links. Equivalently treat
their component names as separate until that leaf, join them there and use one physical vertex.
Every nontrivial star at a leaf has another endpoint outside it, so its name already counts toward
the crossing bound. Each leaf still contains at most one service candidate. All these stars are
attached to forced services. Thus the connectivity width is $O(B+K+1)$, and the bits and list
guesses give the stated time by \eqref{eq:10}. Equations \eqref{eq:38} and \eqref{eq:33} and Lemma~\ref{thm:6} give additive error
$O(\eta Q)$. This proves the first assertion.

\paragraph{Using the two opposite-color neighbors.}
For the second assertion, choose $q_i$ whose lifting
witness $v_i$ minimizes $h_i$ among the retained witnesses. Distances are computed in the sampled
translation. For polygons one can enumerate features, and for disks use radial distance. Comparisons
involve a bounded number of operations on algebraic quantities of bounded degree. Let $u_i$ be the
lifting witness of $x_i$. Its two tour neighbors are distinct and have opposite color to $i$, so
\[
 \sum_i h_i(u_i)\le 2(Q+O(\eta Q)),\qquad h_i(v_i)\le h_i(u_i).
\]
If $h_i(u_i)>cd_i$, then $\|u_i-v_i\|_2^2/d_i\le h_i(u_i)/c$. Otherwise both points are in $S_i(h_i(u_i))$ and \eqref{eq:35}
gives the bound $C h_i(u_i)$. For $\delta\le d_i\le U$, going to proxies adds $O(\delta)$ per label up to constant
factors, since $\delta^2/d_i\le\delta$. There are $O(1)$ regions of diameter above $U$ by (D) and each contributes
$O(U)$. Smaller frozen labels contribute zero. Thus \eqref{eq:36} holds with $F=1$, proving the PTAS.
\end{proof}

For a disk of diameter $d_i$, a sufficient condition for \eqref{eq:35} is that $S_i(t)$ lie in a cap of depth $O(t)$
for each such $t$. Indeed, if $p$ is the point of tangency at the tip of the cap, the disk equation gives
$\|x-p\|_2^2\le d_i\dist(x,\text{tangent at }p)$. For example, this applies when for each disk all opposite-color
disks lie in the exterior closed half-plane of one supporting line of that disk. The line can depend
on the disk. The condition allows tangency.

\subsection{The obstruction for globally fat neighborhoods}\label{subsec:10.7}
\begin{theorem}\label{thm:21}
Alternating planar TSPN is APX-hard on simple orthogonal polygons of constant
combinatorial complexity and ply at most two. Each polygon $P_i$ contains a disk of radius at least
$d_i/6$, and these disks are pairwise disjoint. Even the homothetic copies of all the polygons at ratio
$1/4$ about their respective disk centers are pairwise disjoint. The same conclusions hold for ordinary
TSPN.
\end{theorem}

\begin{proof}
We give an L-reduction from minimum vertex cover on graphs of maximum degree three
\cite[Theorem~3.1]{ak}. Remove isolated vertices. Write $q\ge 2$ for the number of vertices, $m$ for the
number of edges and $\tau$ for the minimum cover size. We have $m\le 3q/2$ and $q\le 4\tau$, since the
closed neighborhoods of a cover contain all vertices.

\paragraph{An exact metric calculation.}
Take as anchors all $h=6q+4$ lattice points on the boundary of
$[0,3q]\times[-2,0]$. Provide an optional site
\[
  p_i=(3i+1/2,6/5),\qquad 0\le i<q,
\]
for each vertex. The shortest ordinary cycle through the anchors and the sites indexed by $S$ has
length exactly
\begin{equation}\label{eq:39}
  h+\tfrac85|S|.
\end{equation}
Charge $1/2$ per anchor end of an edge and $4/5$ per site end. Distinct anchors are at least one
apart, an anchor and a site at least $\sqrt{(1/2)^2+(6/5)^2}=13/10$ apart, and distinct sites at least
three apart. This gives the lower bound. Follow the rectangle perimeter, replacing the unit edge
immediately below each selected site by the two edges through that site. These replacements are
independent and each costs an extra $8/5$.

\paragraph{Two choices at the bottom of each polygon.}
Put $\delta_0=1/(100q^3)$. At each anchor place two
disjoint small axis-parallel squares, one per color, within distance $\delta_0$ of the anchor. For example,
use side $\delta_0/4$ and horizontal offsets $\pm\delta_0/2$ of their centers. For each graph edge make two separate
polygons, one of each color. Index the $2m$ polygons by $j=1,\ldots,2m$ and set
\[
  H_j=100q\,4^j,\qquad w=\delta_0/100,\qquad X=3q+1.
\]
For each endpoint $i$ of an edge polygon assign a closed interval $I_{ij}$ of width $w$ within distance $\delta_0$ of
$3i+1/2$. Make all these intervals pairwise disjoint, with positive gaps. At most six are needed per
vertex. For the polygon of edge $ik$, let $l_j$ be the leftmost endpoint of its two intervals. Take the
union
\[
 \begin{aligned}
  &(I_{ij}\cup I_{kj})\times [6/5,H_j+w],\\
  &[l_j,X+w]\times[H_j,H_j+w],\\
  &[X,X+H_j]\times[H_j,2H_j].
 \end{aligned}
\]
The two arms attach to one bar, which joins a square on the right. The union is a simple orthogonal
polygon with a constant number of vertices. Its diameter is at most $3H_j$ and the square supplies
the disk of radius $H_j/2$. The square and bar of one index are in a height interval disjoint from
those of every other index. At any point at most one vertical arm can also be present, and all
arms lie left of the squares. This proves the ply bound. Contraction by $1/4$ about the square
center sends the entire polygon into that square, by the coordinate bounds on the arms. The small
anchor squares satisfy the same assertions. The heights are exponential, with only $O(q)$ bits.

\paragraph{Gap preservation.}
There are $n=2(h+m)$ labels. Assign each graph edge to an endpoint in a
minimum cover. Use the two arm tips near the corresponding site for its two labels. Along the
cycle in \eqref{eq:39}, put all assigned pairs at a site consecutively, always red then blue, and do the same
at the anchors. Moving from the ideal positions costs at most $2n\delta_0$. Thus
\begin{equation}\label{eq:40}
  Q\le h+\tfrac85\tau+2n\delta_0<10q.
\end{equation}

Consider a feasible tour of length $W$. If an edge service lies at or above the height of its bar,
the distance from an anchor alone implies $W\ge 100q$. In this case return all vertices. Otherwise
every edge service lies on an arm. Project by $(x,y)\mapsto(x,\min(y,6/5))$, a nonexpansive map. Move
projected services to their respective anchors or sites, at cost at most $2n\delta_0$. The set $S$ of distinct
sites used covers every edge. For a lower bound we may now forget colors and shortcut repeated
points. Equation \eqref{eq:39} gives
\[
  h+\tfrac85|S|\le W+2n\delta_0,\qquad W-Q\ge\tfrac85(|S|-\tau)-4n\delta_0.
\]
Since $4n\delta_0<4/5$ and $|S|-\tau$ is integral, this implies $|S|-\tau\le(5/4)(W-Q)$. In the high-service
case the same bound holds for the cover of all vertices by \eqref{eq:40}. Together with $Q<40\tau$ this proves
the L-reduction. For ordinary TSPN keep a single square per anchor and a single polygon per edge.
The same two estimates apply. If necessary, obtain service points by choosing one intersection per
region along the tour.
\end{proof}

\paragraph{Scope of the hardness result.}
The abstract of the proceedings paper~\cite{mitn} describes an extension to regions that may
intersect arbitrarily. If only the inscribed disks must be disjoint, this extension would cover our
construction even for ordinary TSPN. Theorem~\ref{thm:21} rules out this interpretation unless
$\mathrm{P}=\mathrm{NP}$. The main theorem of the 2017 manuscript~\cite{mitnarx} concerns pairwise
disjoint connected regions. In particular, the ordering of protrusions in the discussion of
Lemma~4.1 of~\cite{mitnarx} relies on disjointness. Here the bars cross other arms.
See also Spirkl~\cite{spirkl} for a discussion of the guillotine argument. The reduction produces
neither disjoint disks nor regions that are locally fat with a uniform constant.

The next corollary addresses the extension to sets of points in disjoint fat polygons
discussed in~\cite[Section~5]{mitnarx}.

\begin{corollary}[Eligible subsets of disjoint containers]\label{thm:22}
If only a given pair of points in each
globally fat container can be served, the same hardness holds with \emph{pairwise disjoint} connected
orthogonal containers, for both tour conventions.
\end{corollary}
\begin{proof}
Retain the anchors, specifying two eligible points in each small square. For edge polygon $j$
use the two endpoint abscissas at height $y_j=6/5+\delta_0 j/(2m+1)$. With $a_j$ the lesser abscissa, give
these two points the container
\[
  [a_j,H_j+w']\times[y_j-w',y_j]\ \cup\ [H_j,2H_j]\times[y_j-H_j,y_j],
  \qquad w'=\frac{\delta_0}{4(2m+1)}.
\]
Each new strip passes above the preceding containers and its square starts to their right. The
strips miss the anchors. The large square makes the container globally fat. Every eligible point is
within $\delta_0$ of its ideal location, so the preceding proof applies directly, without the height test. The
eligibility restriction is essential to this corollary.
\end{proof}

\section{Hardness of excess and of total length}\label{sec:11}

\subsection{The matching baseline}\label{subsec:11.1}

\begin{proof}[Proof of Theorem~\ref{thm:2}]
Use Hamiltonian cycle in induced square-grid graphs~\cite{ips}. Color vertices
by parity and test connectedness, equal class sizes and existence of a perfect matching of grid
edges. These polynomial tests retain every yes-instance. Let $F$ be such a matching, $n\ge 4$, and let
$f(n)\ge 1$ be an integer with a polynomial-time computable binary expansion. Move every blue
vertex toward its partner a distance $\delta=1/(8nf(n))$.

Partners are now at distance $1-\delta$. Other unit edges have length at least one by perpendicularity
or opposite direction. Nonunit red--blue pairs had distance at least $\sqrt{5}$ by parity, and same-color
distances are at least $\sqrt{2}-2\delta>1-\delta$. Thus $F$ is the unique minimum matching and consists
of mutual nearest neighbors. Every tour uses at most $n/2$ partner edges, so $E^*\ge n\delta/2>0$. In
a yes-instance the grid cycle has cost at most $n(1+\delta)$ and $f(n)E^*\le 2nf(n)\delta=1/4$. A tour
using any original nongrid pair has excess at least $\sqrt{5}-1>1$. Checking the original pairs of an
approximate solution therefore decides Hamiltonicity.

Translate the connected grid into $[0,n-1]^2$ and multiply by $1/\delta$. The resulting integer
coordinates are bounded by $8n^2 f(n)$. Use $f(n)=2^{n^a}$ or an integer polynomial dominating the
target factor.
\end{proof}

The hardness can also be expressed in terms of the input length. Let $N$ be the number of bits in the binary encoding of the instance.
For every fixed $0<\beta<1$, approximating the excess within a factor of $2^{N^\beta}$ is NP-hard.
Indeed, choose an integer $a>\beta/(1-\beta)$. The construction gives $N=O(n^{a+1})$, so $N^\beta<n^a$ for sufficiently large $n$. The finitely many smaller instances can be solved by enumeration.
The polynomial-coordinate statement of Theorem~\ref{thm:2} uses a different choice of $f(n)$.

\subsection{Congruent color classes on a lattice}\label{subsec:11.2}

Use the notation of Theorem~\ref{thm:3}. Let $m=|P|\ge 3$, $h=\sqrt d$, and let $\TSP(P)$ denote the ordinary
Euclidean optimum. Write
\[
 A_a=\tfrac12\left(\sqrt{s^2+a^2d+2as}+\sqrt{s^2+a^2d-2as}\right),
 \qquad D_a=A_a-|a|h
\]
for a nonzero color difference $a$ of magnitude at most $k-1$. Define $B_0=2m(k-1)h+mD_{k-1}$.

\begin{lemma}[Gap transfer]\label{thm:23}
In each version of Theorem~\ref{thm:3}, the optimum $Q$ satisfies
\begin{equation}\label{eq:41}
 \frac{s}{2}(\TSP(P)-m)\le Q-B_0\le\frac{3s}{2}(\TSP(P)-m).
\end{equation}
For two colors $B_0=m(h+A_1)$ and the same-site pairs form the unique minimum matching.
\end{lemma}

\begin{proof}
Orient each step by the traversal. Each given transition $i\to j$ induces a bijection of
$P$ to itself. Thus the site increments $z=y-x$ sum to zero separately for that transition. For
$a=j-i$ we may use
\[
 \bar c_a(z)=\|sz+a\mathbf u\|_2-\frac{as}{A_a}\langle\mathbf u,z\rangle
\]
without changing the total. Rationalizing the two square roots gives $\bar c_a(\pm e_i)=A_a$ for every
coordinate unit vector. Also $s\le A_a\le s+|a|h$ by convexity and the triangle inequality. For
$t=\|z\|_2>1$, integrality gives $t\ge\sqrt2$, so
\[
 |\bar c_a(z)-A_a-s(t-1)|\le |a|h(t+2)\le(s/2)(t-1).
\]
The last step follows from $(t+2)/(t-1)\le 4+3\sqrt2$ and $s\ge 16d|a|$. This estimate holds at $t=1$
by the exact unit calculation. At zero the cost is $|a|h$. Nonzero unadjusted moves cost at least
$s-|a|h>|a|h$, proving the matching assertion.

The function $A_a$ is even and $h$-Lipschitz in $a$, since it averages the norms of $se_1+a\mathbf u$ and
$-se_1+a\mathbf u$. Thus $D_a\ge D_{k-1}\ge s/2$. The sum of all same-site base charges $|a|h$ is at least
$2m(k-1)h$, by the variation of the color order between its extremes and back. If $j_0$ steps change
sites and their projected walk has length $W_1$, then $j_0\ge m$ and $W_1\ge\TSP(P)$ by shortcutting.
The tour cost minus $B_0$ is at least
\[
 (j_0-m)D_{k-1}+(s/2)(W_1-j_0)\ge (s/2)(\TSP(P)-m).
\]
Conversely expand each site of an optimal ordinary tour into its copies in increasing order. The
variation is minimal, all $m$ changes of site use difference $-(k-1)$ and the upper estimate follows.
\end{proof}

\subsection{The complexity assumption and its consequences}\label{subsec:11.3}

The Satisfiability Hypothesis of Stearns and Hunt~\cite{sh} asserts that for every fixed $0<\delta<1$,
CNF satisfiability on inputs of bit length $L_0$ has no deterministic $2^{O(L_0^{1-\delta})}$-time algorithm. We
use the following consequence of SH from the MIT Hardness Group~\cite[Corollary~5.1]{mit}. For some
constant $\rho>0$, distinguishing satisfiable 3-CNF formulas with $q$ clauses from those for which every
assignment falsifies at least $\rho q$ clauses has no $2^{O(q^{1-\delta})}$-time algorithm for any fixed $\delta>0$. Their
argument uses the nearly linear size PCP theorem.

The distinction from ETH matters here. Deterministic $2^{o(v)}$-time algorithms up to polynomial
input factors for 3-SAT on $v$ variables~\cite{openai,anthropic} also decide the satisfiable versus constant-gap promise.
Removing unused variables gives $v\le 3q$, so the promise also admits time $2^{o(q)}$ on ordinarily
encoded formulas. Neither ETH nor Gap-ETH supplies a lower bound here. A sublinear exponent
can still be $q^{1-o(1)}$, as allowed by SH.

\begin{lemma}[Occurrence reduction]\label{thm:24}
From the preceding promise one obtains in polynomial time a
formula of width at most three with $O(q\log(2q))$ variables and clauses and at most three occurrences
per variable. Satisfiability is preserved, and in the no-case every assignment violates $\Omega(q/\log(2q))$
clauses.
\end{lemma}

\begin{proof}
Replace a variable with $r$ occurrences by $t=2^{\lceil\log r\rceil}$ copies indexed by a Boolean cube,
using distinct copies in the $r$ positions. For each cube edge add both implications between its ends.
Rounding to the majority can spoil at most one original clause per minority vertex. A set $S$ of
at most $t/2$ cube vertices has at least $|S|$ boundary edges. To see this, route every ordered pair
from $S$ to its complement by flipping differing coordinates in order. A specified directed edge at
coordinate $i$ is used by at most $2^{i-1}2^{\log t-i}=t/2$ ordered pairs, by fixing the destination prefix and
source suffix. Count the first outward edge of each path. Each disagreeing cube edge violates one
implication, so the modified formula still has at least $\rho q$ false clauses in the no-case. Its maximum
occurrence count is $D=O(\log(2q))$.

Finally split a variable of degree $r'\ge 2$ into $r'$ occurrence copies and join them by a directed
cycle of implications. Each copy occurs at most three times. If $e_0$ clauses are false then at most
$e_0$ cycles are nonconstant. Making each constant spoils at most $De_0$ additional clauses. Thus
$(D+1)e_0\ge \rho q$. Uniform assignments to copies preserve satisfiability in both steps.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:3}]
A grid Hamiltonian cycle exists precisely when $\TSP(P)=m$. Otherwise
$\TSP(P)\ge m+\sqrt2-1$. In the yes-case $Q=B_0\le 2sm$. By the proof of Lemma~\ref{thm:23}, a tour
that changes sites more than $m$ times or uses any nonunit change has excess over $B_0$ at least
$(s/2)(\sqrt2-1)>s/10$. Accuracy $1/(20m)$ suffices. Checking these two combinatorial conditions
recovers a unit Hamiltonian cycle in the remaining case. Apply~\cite{ips}, padding with zero coordinates
for $d>2$. This proves the FPTAS claim without any fine-grained hypothesis.

For the SH assertion we use only the geometric construction and decoding in~\cite[Section~6.1,
proof of Theorem~6.2]{kbnw}, based on~\cite{grid}. On a width-three formula of maximum
occurrence three and size $p_1$ it gives $m=O_d(p_1^{d/(d-1)})$ integer sites. Satisfiable formulas give
length $m$. A tour of length $m+\Delta$ yields an assignment violating at most $90\Delta$ clauses by the
damaged-gadget count in that proof. In detail, at most $4\Delta/(\sqrt2-1)$ gadgets can be damaged,
each affects at most three variables, and each such variable occurs in at most three clauses. The
undamaged variables satisfy every clause involving only those variables. Thus the loss is at most
$36\Delta/(\sqrt2-1)<90\Delta$ for $\Delta>0$, and zero at equality. These are properties of the reduction
independent of its original complexity assumption.

Apply Lemma~\ref{thm:24}. In the no-case every ordinary tour has length at least $m+cq/\log(2q)$ for a
fixed $c>0$, with $m\le C_d(q\log(2q))^{d/(d-1)}$. Thus for a sufficiently small positive constant $c_d$ we
may take a relative gap
\[
 \alpha=c_d\,q^{-1/(d-1)}(\log(2q))^{-1-d/(d-1)}.
\]
Use a rational lower estimate within a factor two, shrinking the constant if needed. The colored
yes-optimum is $B_0$, and the no-optimum is at least $B_0+s\alpha m/2\ge(1+\alpha/4)B_0$. Accuracy $\alpha/8$
separates them. Evaluate lengths and $B_0$ by rational intervals of width less than $\alpha B_0/64$ for each
total, using polynomially many bits. The output size is polynomial in $q$ and
\[
 n=km\le q^{d/(d-1)+o(1)},\qquad 1/\eps\le q^{1/(d-1)+o(1)}.
\]
Even allowing a polynomial factor in the input size, the time in~\eqref{eq:3} becomes $2^{O(q^{\gamma+o(1)})}$, contrary to the SH consequence with, for example, $\delta=(1-\gamma)/2$.
The exact and accuracy-only exclusions follow by dropping the other term.
\end{proof}

In particular a bound $n^{O((1/\eps)^{d-1-\delta})}$ with no additional accuracy-dependent factor
is excluded for each fixed $0<\delta<d-1$, since on these instances $\log n=O_d(\log(1/\eps))$. For
unrestricted bipartite inputs one can also simply color the lattice by parity, rejecting unequal
classes. A unit Hamiltonian cycle alternates, and every alternating tour is an ordinary tour. This
gives the same decision gap directly.

\section{Parallel copies and excess over matching}\label{sec:12}

Take sites $P$ in a hyperplane, with one red copy of each at height zero and one blue copy at height
$h>0$ in the normal direction. Write $m=|P|$, $n=2m$. The minimum matching is vertical. Define
\[
 w(x,y)=\sqrt{h^2+\|x-y\|_2^2}-h
 =\frac{\|x-y\|_2^2}{\sqrt{h^2+\|x-y\|_2^2}+h}.
\]
Projection of an alternating tour gives a closed walk using each site twice whose $w$-cost is precisely
its excess. Conversely any cyclic sequence with two occurrences at each site, one at an even and
one at an odd position, gives such a tour. This parity requirement will be useful below.

\begin{proposition}[Total length with large separation]\label{thm:25}
For every fixed $c\ge 0$, exact optimization is
NP-hard and no FPTAS exists unless $\mathrm P=\mathrm{NP}$ in $\R^3$, even if the plane separation is at least $n^c$
times the diameter of either class.
\end{proposition}

\begin{proof}
Take a connected induced planar grid instance on $m\ge 3$ sites~\cite{ips}, set $p_1=4n^{\lceil c\rceil+1}+2$,
multiply the sites by $2p_1$ and use height $p_1^2-1$. The original diameter is at most $m-1$, so the
separation condition holds. Vertical edges cost $p_1^2-1$, grid moves cost $p_1^2+1$ and all other moves
cost at least $\sqrt{p_1^4+6p_1^2+1}>p_1^2+2$. At most $m$ vertical edges can occur. The minimum is
$2mp_1^2$ if the grid is Hamiltonian and exceeds $2mp_1^2+1$ otherwise. Accuracy $1/(4mp_1^2)$ permits a
combinatorial decision as in the preceding proof.
\end{proof}

\begin{theorem}[A constant factor for excess]\label{thm:26}
For orthogonally translated copies in any dimension
and every rational $\zeta\in(0,1)$ there is a deterministic polynomial-time $(11/4+\zeta)$-approximation to
the excess $E^*$.
\end{theorem}

\begin{proof}
Let $T$ be a Euclidean MST of the sites, also an MST for $w$ by monotonicity. Projection
gives a spanning walk, so $w(T)\le E^*$. The one-site case is immediate. We first justify using
squared Hilbert distances for $w$. For $r\ge 0$, integration by parts gives
\[
 \sqrt{h^2+r^2}-h=\frac{1}{2\sqrt\pi}\int_0^\infty e^{-h^2t}(1-e^{-tr^2})\,t^{-3/2}\,dt.
\]
The matrix $(e^{-t\|x-y\|_2^2})_{x,y}$ is positive semidefinite, by factoring out $e^{-t\|x\|_2^2}e^{-t\|y\|_2^2}$ and expanding
$e^{2t\langle x,y\rangle}$ in tensor powers. Hence $\sum_{x,y}c_x c_y w(x,y)\le 0$ for $\sum_x c_x=0$. For an anchor $o$ the matrix
with entries $(w(x,o)+w(y,o)-w(x,y))/2$ is positive semidefinite by adjoining the compensating
coefficient at $o$. Its Gram vectors, denoted again by their site names, realize $w(x,y)=\|x-y\|^2$.

Root $T$ at a leaf. Independently at each vertex $v$ with $k$ children permute their recursively constructed blocks uniformly, writing the blocks as $B_1,\ldots,B_k$. Ordinarily the block is $(v,B_1,\ldots,B_k,v)$.
For $k=2$ use this form with probability $2/3$, and each of $(v,B_1,v,B_2)$ and $(B_1,v,B_2,v)$ with
probability $1/6$. All blocks are even and each site's two occurrences are of opposite parity, by
induction. The root has one child and its block closes for free.

Write $T_v$ for the subtree rooted at $v$. Let $F_v$ be the expected squared-distance cost starting at
$v$, reading its block and returning to $v$. By reversal symmetry the expected first and last vectors
of the block are both $v+a_v$. Index children by their names $i$, and put $x_i=i-v$, $z_i=x_i+a_i$,
$S=\sum_i z_i$. Then $a_v=S/12$ for two children and zero otherwise. We claim
\begin{align}
 F_v&=\sum_i F_i+2\sum_i\norm{x_i}^2+4\sum_i\langle x_i,a_i\rangle
    +\lambda\left(\sum_i\norm{z_i}^2-\norm{S}^2\right),\label{eq:42}\\
 \lambda&=\begin{cases}
 0 & k\le 1,\\
 2/3 & k=2,\\
 2/k & k\ge 3.
 \end{cases}\notag
\end{align}
To see this, first return to $v$ between every two blocks. Moving the base of child $i$'s excursion from
$i$ to $v$ adds $2\norm{x_i}^2+4\langle x_i,a_i\rangle$ in expectation. Omitting $v$ between consecutive child blocks $i,j$
saves $2\langle z_i,z_j\rangle$ by independence. Each ordered pair is adjacent with probability $1/k$ in a uniform
permutation, and for two children the intervening $v$ is omitted with probability $2/3$. This gives
\eqref{eq:42}.

Inductively $F_v\le(11/4)w(T_v)-96\norm{a_v}^2$ for the subtree $T_v$. It holds at a leaf. The term $\lambda\norm{S}^2$
pays for $96\norm{a_v}^2$ exactly when $k=2$ and suffices in every case. For each child, completing the
square gives
\begin{align*}
 \lambda\norm{x}^2+(4+2\lambda)\langle x,a\rangle-(96-\lambda)\norm{a}^2
 &\le\left(\lambda+\frac{(2+\lambda)^2}{96-\lambda}\right)\norm{x}^2\\
 &\le\tfrac34\norm{x}^2\qquad(0\le\lambda\le 2/3).
\end{align*}
Together with the $2\norm{x_i}^2$ terms this proves the induction. At the root $F_v$ is the expected excess,
bounded by $(11/4)E^*$.

For a deterministic implementation compute rational upper costs between $w$ and $(1+\zeta/3)w$,
using the rationalized formula and retaining exact zeros. Use conditional expectations on these
costs. In a bottom-up pass keep the distributions of first and last sites and the expected internal
cost of each block. For a fixed ordering, add child costs and the expected costs of consecutive
endpoint pairs using the two independent distributions. For a uniformly permuted remaining
suffix each child is first or last with probability the reciprocal of the suffix size, and each ordered
distinct pair has that same adjacency probability. The two-child alternatives can be enumerated
directly. These rules evaluate the conditional mean in polynomial time after any fixed local choices
and permutation prefixes. Fix one choice at a time without increasing that mean. The rational
probabilities have polynomial bit length, as a common denominator divides a product of local
factorials and powers of six. The returned excess is at most $(1+\zeta/3)(11/4)E^*$.
\end{proof}

\begin{theorem}[Hardness of excess for parallel copies]\label{thm:27}
In $\R^4$ it is NP-hard to approximate
excess within any fixed factor strictly below $535/534$, even for orthogonally translated copies with
$h\ge n^c\operatorname{diam}(P)$ for any fixed $c\ge 0$. This hardness also holds when every vertical edge is required.
\end{theorem}

\begin{proof}
We adapt the three-dimensional construction for squared distances in~\cite[Theorem~5.2]{squared}.
Start with a symmetric $(1,2)$-TSP instance on $q\ge 3$ vertices with weights $d_{ij}$. Approximation
below $535/534$ is NP-hard~\cite[Corollary~4]{ks}. Enumerate unordered pairs by $r=1,\ldots,\binom q2$. Cluster
$i$ has a vertical spine $(10i,10i,z)$ from $z=10$ to $10\binom q2$. At the level $z=10r$ for pair $i<j$, extend
from spine $i$ in the positive first direction to $(10j-1,10i,10r)$, and from spine $j$ in the negative
second direction to $(10j,10i+d_{ij}-1,10r)$. The two tips have squared distance $d_{ij}$. They are
the nearest points of their two arms. Arms at different levels are separated by at least ten. An
arm and any foreign spine differ by at least ten in the coordinate constant along the arm. These
observations give minimum squared intercluster distance exactly $d_{ij}$.

Subdivide every unit of every spine and arm into $q^6$ equal parts, identifying common junctions.
The total tree length is $O(q^3)$, so there are $m=O(q^9)$ sites. Take the two copies in the fourth
direction with an integer $h\ge q$ satisfying the separation promise, of polynomial magnitude for
fixed $c$. Write
\[
 a=\sqrt{h^2+1}-h,\qquad b=\sqrt{h^2+2}-h.
\]
Here $\sqrt2\le b/a\le 2$ for $h\ge 0$, and $b/a\to 2$ as $h\to\infty$, by rationalization. The intercluster lower
costs $a,b$ form a metric. Project a tour to the clusters and shortcut. If the resulting ordinary tour
has $t$ weight-two steps, its cost $qa+(b-a)t$ is at most the original excess.

Conversely realize the intercluster moves of any ordinary tour at the specified tips. Each cluster
can be visited between its two selected tips in a Hamiltonian path of jumps of at most three
subdivision edges. Remove the edges of the unique tip-to-tip tree path. Process the remaining
rooted components in path order. Within each component do a depth-first walk, listing even-depth
vertices on first arrival and odd-depth vertices on last departure. Between listed vertices at most
three edges are traversed. Indeed after an even arrival one either descends to an odd leaf or to
an even grandchild, or returns through the odd parent. After an odd departure one returns to
an even parent and either descends through an odd child or ascends to the odd grandparent. In
both cases the next listing is reached within three steps. The list starts with its root and ends
at a neighbor of the root if nontrivial. Consecutive components therefore join within two steps,
and the last component is a singleton because the tip is a leaf. Expand each site into its two
consecutive copies. Vertical moves cost zero in excess. The internal jumps cost in total at most
$O(q^9)9q^{-12}/(2h)=O(aq^{-3})$.

Let $t^*$ be the minimum possible number of weight-two steps. A factor $1+\rho$ for excess would
yield
\[
 \frac{t-t^*}{q+t^*}\le\rho\,\frac{a}{b-a}+O(q^{-4})=\rho+o(1),
\]
using $qa+(b-a)t^*\le a(q+t^*)$. For $\rho<1/534$ this violates~\cite{ks} for large $q$, with the finite
remaining sizes solved directly. The constructed upper-bound tour uses all vertical edges.
\end{proof}

\begin{proposition}[Total length in logarithmic dimension]\label{thm:28}
There is a constant $\rho>0$ for which a
$(1+\rho)$-approximation to total length is NP-hard in dimension $O(\log n)$, even for two translated
copies on parallel hyperplanes.
\end{proposition}

\begin{proof}
Use Trevisan's constant-gap Euclidean TSP instances~\cite{trevisan} on $m$ points of largest coordinate
span $D>0$ and optimum $Q\ge D$. Choose a positive rational $\rho$ so that $(1+\rho)^2$ is below the
forbidden factor. Put the copies at separation $\tau=\rho D/(2m)$. Projection and shortcutting recover
an ordinary tour at no greater cost. Expanding consecutive pairs adds at most $2m\tau$ to an ordinary
optimum. Thus $Q\le\ALT\le(1+\rho)Q$, giving the claim.
\end{proof}

\section{Further Directions}\label{sec:13}

Can one obtain a PTAS in every fixed dimension? For fixed accuracy the entropy argument uses
$m$ of order $\sqrt L$. In dimension four the current $m^3$ term would need to fall to $O(L)$ for polynomial
time. The issue is the total boundary description length, even though the connectivity width is
independent of $n$.

In the plane can the bound $2^{O(1/\eps)}\poly(n)$ for ordinary Euclidean TSP be reached with
alternation? In three dimensions is an EPTAS possible? The SH bounds rule out fixed power
improvements below $(1/\eps)^{d-1}$ in an accuracy-only exponent. They do not resolve either question.
For flexible transitions, can a reference measure be computed before choosing the transitions?
Finally, does excess over matching for orthogonally translated planar sites in $\R^3$ admit a PTAS?

Does alternating TSPN admit a PTAS for pairwise disjoint disks of arbitrary radii without
an enlargement margin? Section~\ref{sec:10} gives a QPTAS. A proof based on changing a service point
at cost proportional to its disk diameter must contend with the logarithmic example following
Corollary~\ref{thm:18}. The corresponding question for pairwise disjoint connected globally fat polygons
also remains open here.

\renewcommand{\bibsection}{\section*{\refname}\addcontentsline{toc}{section}{\refname}}
\renewcommand{\bibfont}{\small\setlength{\rightskip}{0pt plus 3em}}
\setlength{\bibsep}{3pt plus 1pt minus 1pt}
\bibliographystyle{plainnat}
\bibliography{Euclidean_Bipartite_TSP}

\section*{AI disclosure}
\pdfbookmark[1]{AI disclosure}{aidisclosure}
This work represents a human--AI collaboration between the authors and OpenAI's ChatGPT. AI contributed substantially to the development of the algorithmic ideas, hardness arguments, proofs, and exposition.
Mitchell's work was supported in part by a grant of access to OpenAI models
through the ChatGPT for Academic Researchers program.

\end{document}